\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Index-One Hasse Principle Failures in Every Genus above One and Rational Points on Superelliptic Curves},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\colorlet{ink}{black}
\colorlet{sea}{black!86}
\colorlet{grayt}{black!72}
\allowdisplaybreaks[2]
\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\begin{document}
\title[Index-one Hasse principle failures]{Index-One Hasse Principle Failures in Every Genus above One and Rational Points on Superelliptic Curves}
\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 18, 2026}
\begin{abstract}
Given any number field \(K\) and any cubic field extension \(L/K\),
we construct double covers of a single elliptic curve over \(K\)
in every genus \(g\ge2\), with points everywhere locally, an \(L\)-point,
index one and empty Brauer--Manin set. Their branch divisors are
Zariski dense in the complete linear system of \((2g-2)O\).
One multiplication map of \(2\)-power degree on the elliptic curve
detects the obstruction in all genera, without assuming finiteness
of the Tate--Shafarevich group. Over a number field, for
\(g\ge3\) and any elliptic curve with finite Mordell--Weil group, we
can prescribe splitting at any closed point of odd degree between
three and \(2g-3\). We also construct geometrically cyclic covers of the rational line with local points
everywhere, a rational divisor of degree one and no rational point. One cyclic
construction has eight branch points and uses the primitive solutions of
\(x^2+y^3=z^7\). A second gives, for every odd \(r\ge3\) and every positive
multiple \(d\) of four or six, infinitely many geometric isomorphism classes of
index one and genus \((r-1)(d-1)\). Allowing all even \(d\ge4\) in degree two gives Hasse failures
in every odd genus at least three. We also determine the rational points
on ten families of diagonal curves and six pairs of reciprocal hyperelliptic
models by matching local valuations with four classically solved signatures.
These conclusions are unconditional. Separate hypotheses on primitive power
triples, sums of two cubes and gaps between perfect powers give wider
classification criteria, including effective finiteness for a fixed rational
gap with two varying exponents and one bounded denominator.
Using a stated number-field \(abc\) estimate, we give a finite
description for all hyperbolic exponent pairs with independent
\(S\)-unit coefficients over a fixed number field. Ideal classes
control the passage from bounded parameters to coordinates.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
A rational point on a curve over \(\mathbb Q\) supplies both a point over
every completion and a divisor of degree one over \(\mathbb Q\). We ask how
explicitly one can arrange both necessary conditions while preventing a
rational point. We also ask the complementary question of how to force a
short, nonempty list of rational points in all members of a family of
growing genus. Both questions can be addressed by controlling prime
valuations on a rational line.

Coray and Manoil \cite[Proposition 4.6]{CM} exhibited a
genus-two failure of index one by mapping to an elliptic curve with
a single rational point. Siksek \cite[Theorem 1.2 and Section 2]{SikBM}
explained its Brauer--Manin obstruction using the same quotient.
We keep that elliptic curve fixed and let the branch divisor move in
a complete linear system. Our construction prescribes an odd-degree
split fibre while excluding all rational lifts. To ensure local
solubility at large primes, we choose one-parameter families avoiding
geometrically split reductions except at a controlled parameter.
This gives density even when the genus is fixed.

To prescribe the cubic extension over an arbitrary number field we
vary the elliptic quotient first. The twist arguments of Mazur and
Rubin \cite[Propositions 5.2 and 5.3]{MR} let us annihilate its
\(2\)-Selmer group while keeping a local condition at a dyadic place.
Stoll's comparison with finite abelian descent \cite[Theorem 7.1]{StollD}
then forces the image of any Brauer--Manin point to be the origin
at that place. This allows us to exclude such points without any
assumption on the odd primary parts of the Tate--Shafarevich group.

There is an extensive literature on failures of the Hasse principle.
Poonen \cite{Poonen} constructs curves over global fields with a prescribed
finite number of points and local points everywhere. Dong Quan
\cite{Dong,Dong2} gives hyperelliptic families, in particular arithmetic
families in every genus at least two, with a Brauer--Manin explanation.
Watson \cite{Watson} studies twists of a fixed superelliptic curve. Our
goal is to give variable branch configurations, explicit local witnesses and,
in specified families, coprime degrees of zero-cycles. The cyclic constructions over the line do not require a
Brauer--Manin computation.

On the Diophantine side, Darmon and Granville \cite[Theorem 2]{DG}
prove finiteness for generalized Fermat equations of fixed hyperbolic
signature and coefficients. The stronger information used here comes from
the explicit classifications by Poonen, Schaefer and Stoll \cite{PSS}
and Bruin \cite{B8,B45,B9}. Three differences are relevant. We keep track of
which member of a primitive triple receives each prime of a coefficient.
We can impose two overlapping triples at once. Finally, a signature of
arbitrarily large entries can sometimes be reduced to one fixed small
signature by divisibility. The last observation makes all ten diagonal
applications and all twelve displayed hyperelliptic models independent
of any conjecture on varying signatures.

\subsection{Main results}
All curve point sets refer to smooth projective models unless an affine
or integrality restriction is specified. Write
\(\mathbb Q_v\) for the completion at a place \(v\) of \(\mathbb Q\)
and \(\operatorname{ind}(C)\) for the gcd of the closed point degrees of \(C\).
Our first result separates existence of zero-cycles from existence of
rational points while allowing the branch divisor to vary.

\begin{mainresult}[Hasse failures]\label{iv:A}
Let \(E:y^2=x^3-392\) with origin \(O\), and let \(\mathbb A_{\mathbb Q}\)
denote the adeles. For each \(g\ge2\) a Zariski dense set of branch
divisors in \(|(2g-2)O|\) is realized by degree-two covers
\(C\to E\) over \(\mathbb Q\) with
\[
 \begin{gathered}
 g(C)=g,\quad C(\mathbb A_{\mathbb Q})\ne\varnothing,\quad
 C(\mathbb A_{\mathbb Q})^{\operatorname{Br}(C)}=\varnothing,\quad
 C(\mathbb Q)=\varnothing,\\
 C(\mathbb Q(\sqrt[3]{7}))\ne\varnothing,\qquad
 \operatorname{ind}(C)=1 .
 \end{gathered}
\]
Infinitely many geometric isomorphism classes occur for each \(g\).

More generally, prescribe a number field \(K\) and a cubic field
extension \(L/K\). There is one elliptic curve \(E/K\) such that
for every \(g\ge2\), a Zariski dense set in \(|(2g-2)O|\) occurs
as branch divisors of double covers \(C\to E\) satisfying
\[
\begin{gathered}
g(C)=g,\qquad C(\mathbb A_K)\ne\varnothing,\qquad
C(\mathbb A_K)^{\operatorname{Br}(C)}=\varnothing,\\
C(K)=\varnothing,\qquad C(L)\ne\varnothing,\qquad
\operatorname{ind}(C)=1.
\end{gathered}
\]
Again, infinitely many geometric classes occur for each \(g\).
Moreover, given \(w\mid2\) in advance, the construction admits one
integer \(N\ge1\), independent of \(g\) and the chosen cover in these
dense sets, such that for the covering map \(\phi\)
\[
 \operatorname{Sel}_{2^N}(E/K)=0,\qquad
 \phi(C(K_w))\cap 2^N E(K_w)=\varnothing.
\]
Here the Selmer group is defined using the local Kummer images.

For a separate construction over the line, let \(d\ge4\) be even,
\(r\ge2\), and suppose
\[
 \gcd(d,r)>1\quad\text{or}\quad 4\mid d\quad\text{or}\quad
 6\mid d\quad\text{or}\quad\gcd(r,15015)>1.
\]
For infinitely many primes \(\ell\) the following curves are pairwise
geometrically nonisomorphic and satisfy
\[
\begin{gathered}
 C_\ell:\quad V^r=\frac{U^d+1}{\ell U^d+\ell-1},
 \qquad g(C_\ell)=(r-1)(d-1),\\
 C_\ell(\mathbb Q_v)\ne\varnothing\quad\text{for every }v,
 \qquad C_\ell(\mathbb Q)=\varnothing,\\
 r\text{ odd}\quad\Longrightarrow\quad \operatorname{ind}(C_\ell)=1 .
\end{gathered}
\]
For each pair of coprime integers \(m,n\ge5\) prime to six with
\(7\mid mn\), there also exist infinitely many geometric isomorphism
classes of geometrically cyclic covers with the same local and global
point conditions and
\[
 \begin{gathered}
 \deg(C\longrightarrow\mathbb P^1)=6mn,\quad
 \#\{\text{geometric branch points}\}=8,\\
 g=1+13mn-6m-6n,\quad \operatorname{ind}(C)=1.
 \end{gathered}
\]
\end{mainresult}
Theorem~\ref{thm:dense} and Proposition~\ref{iv:sel} prove the elliptic assertions in
Section~\ref{sec:dense}, where we also treat arbitrary elliptic
curves with finite Mordell--Weil group in genus at least three.
Theorem~\ref{thm:propbase} gives a propagation result over a
base curve of arbitrary genus at least two.
The prime conditions and the second system of equations are explicit in
Theorems~\ref{thm:fareyhyper} and~\ref{thm:fareyhasse}. In degree two
the two-polynomial family yields hyperelliptic examples of every odd genus
\(g\ge3\) by taking \(d=g+1\). The arithmetic arguments use Darmon
and Merel \cite{DM} with modularity \cite{BCDT}, Fermat's last theorem
\cite{Wiles,TW} and the additional fixed signatures specified in the proofs.

By changing the coefficient conditions, the same descent gives curves with
a short prescribed list of points. We use the numerical identities of
Table~\ref{tab:ten}, without any assumption of completeness in varying signature.

\begin{mainresult}[Complete point sets]\label{iv:B}
For a row \((A,B,C;i,j,k)\) of Table~\ref{tab:ten}, take even
\(n,m\) with \(\gcd(n,m)\ge10\), \(i\mid n,\ j\mid m\) and
\(k\mid\operatorname{lcm}(n,m)\). Then
\[
 \{A x^n+B y^m=C\}(\mathbb Q)=\{(\pm1,\pm1)\}.
\]
For even \(n\ge10\), let \((\alpha,\beta,b,u)\) be a row of
Corollary~\ref{cor:twelve} with \(b\mid n\). Then
\[
 \{Y^2=\alpha+\beta X^n\}(\mathbb Q)
 =\{(\pm1,\pm u)\}\ \cup\
 \begin{cases}
 \{(0,\pm1)\},&\alpha=1,\\
 \varnothing,&\alpha\ne1 .
 \end{cases}
\]
All signs vary independently. Interchanging \(\alpha,\beta\) exchanges
the fibres at zero and infinity.
\end{mainresult}
The first equality is proved in Corollary~\ref{cor:obsall}.
The second, including the identification of the reciprocal models, is
proved in Corollary~\ref{cor:twelve}. Pulling these lists back by maps of
the line preserves an exact finite procedure whenever the new branch form is
squarefree.

\subsection{Varying exponents and rational gaps}
Let \(S\) be a finite set of rational primes and write
\(\mathbb Z_S=\mathbb Z[1/q:q\in S]\).
For a rational number \(z\), let \(\operatorname{den}(z)\) be its
positive reduced denominator. We isolate the gap estimate \(\mathrm P\)
of Hotta \cite[Theorem 1.3]{Hotta}, stated in Section~\ref{sec:inputs},
as a hypothesis. The other statements used from that preprint are
logically separate.

\begin{mainresult}[Effective lists]\label{iv:C}
Fix \(K\in\mathbb Q^\times\). For a fixed integer \(m\ge2\), the list
\[
 \big\{(x,y,n)\in\mathbb Z_S^2\times\mathbb Z_{\ge3}:
        y^m=x^n+K,\ x\notin\{0,1,-1\}\big\}
\]
is finite and effectively computable. If \(\mathrm P\) holds, then for
every integer \(B\ge1\) the following list is finite and effectively
computable as well:
\[
 \left\{(x,y,m,n):
 \begin{array}{l}
 y^m=x^n+K,\quad m,n\in\mathbb Z_{\ge2},\\
 x,y\in\mathbb Q\setminus\{0,1,-1\},\\
 \min\{\operatorname{den}(x),\operatorname{den}(y)\}\le B
 \end{array}\right\}.
\]
\end{mainresult}
The first assertion, a direct use of the effective Schinzel--Tijdeman
and superelliptic bounds of B\'erczes, Evertse and Gy\H{o}ry \cite{BEG},
includes \(m=2\) and every genus of the family \(y^2=x^n+K\).
It concerns affine \(S\)-integral points. The second assertion lets
both exponents grow and bounds just one denominator. The two proofs
are given in Section~\ref{sec:ppgap}.

\subsection{The role of the external hypotheses}
Using the strong Fermat--Catalan assertion \(\mathrm{FC}\) in
Theorems~\ref{thm:fareyhasse} and~\ref{thm:fareyhyper} removes the
restrictions \(7\mid mn\) and the disjunction in
Theorem~\ref{iv:A}, respectively. For the latter family the Beal
assertion \(\mathrm{B}\) suffices. A separate input about two cubes
leads to Theorem~\ref{thm:ppcubic} for arbitrary auxiliary degrees.
Under a further effective rational \(abc\) hypothesis we obtain a
uniform finite list of base parameters in Section~\ref{iv:abc},
including for the following family with fixed coefficients and
unrestricted denominators.

\begin{mainresult}[Uniform hyperelliptic determination]\label{iv:D}
Assume \eqref{iv:abchyp}. For \(\alpha,\beta\in\mathbb Q^\times\)
one can compute an integer \(N_{\alpha,\beta}\) and all rational
points of every smooth projective model
\[
                 H_n:\quad Y^2=\alpha+\beta X^n,\qquad n\ge5.
\]
For \(n>N_{\alpha,\beta}\) every rational point projects to
\(0,1,-1\) or \(\infty\). For all \(n\ge5\) the nonexceptional points
and their indices form a single effectively computable finite list
\[
 \{(n,X,Y): (X,Y)\in H_n(\mathbb Q),\quad
                 X\in\mathbb Q\setminus\{0,1,-1\}\}.
\]
\end{mainresult}
The list can be far too large for enumeration in practice.
The proof uses an inequality over \(\mathbb Q\) and the
three positions of a primitive sum. None of the unconditional
point counts invokes that inequality.

\subsection{Independent coefficients over a number field}
Let \(K\) be a number field, let \(S\) be a finite set of finite
places, and let \(U_S\) be the group of elements of \(K^\times\)
with zero valuation off \(S\). Let \(\mathcal O_{K,S}\) be the ring of elements integral outside \(S\). Write \(\mu(K)\) for the roots of
unity in \(K\). Dividing through by the constant coefficient gives the form
below.

\begin{mainresult}[Simultaneous determination]\label{iv:E}
Assume the number-field estimate of Hypothesis~\ref{iv:fieldabc}.
There is an algorithm for all the solutions over \(K\) of
\[
 \begin{gathered}
  a x^n+b y^m=1,\quad a,b\in U_S,\quad xy\ne0,\quad n,m\ge2,\\
  \rho(n,m):=\frac1n+\frac1m+\frac1{\operatorname{lcm}(n,m)}<1 .
 \end{gathered}
\]
A single finite list of parameters \(t=a x^n\) suffices.
For each retained parameter, the admissible exponents on each side
are either all integers at least two or an explicit finite divisor
list, before imposing \(\rho(n,m)<1\). For each admissible pair
there is exactly one orbit under
\[
 (a,x,b,y)\mapsto(a u^{-n},ux,b v^{-m},vy),\qquad u,v\in U_S .
\]
For fixed \(a,b\in K^\times\), the list of tuples with both coordinates
outside \(\{0\}\cup\mu(K)\) is effectively finite. The other tuples
admit finite descriptions by congruences and root tests. In particular
for fixed \(\alpha,\beta\in K^\times\) one can compute all \(K\)-points of
\[
 Y^2=\alpha+\beta X^n,\qquad n\ge5.
\]
Beyond a computable index their projections belong to
\(\{0,\infty\}\cup\mu(K)\).
\end{mainresult}
Section~\ref{iv:fields} distinguishes fixed parameters from fixed
coefficients and treats the remaining signatures with a denominator
condition. It also gives a finite base list for a family with two
distinguished cubic factors.

\section{Preliminaries and notation}
Throughout, a model of a curve means its smooth projective normalization.
A rational point at a pole is counted on this model. A geometrically cyclic
cover becomes cyclic Galois after extension of constants to
\(\overline{\mathbb Q}\). We write \(v_q(q)=1\) for the normalized valuation
at a rational prime \(q\), and use positive denominators in reduced fractions.
The \emph{index} is the gcd of closed point degrees. It is one exactly
when an integral linear combination of closed points has degree one.
The coefficients in this combination need not all be nonnegative.

\subsection{Four signatures and four additional hypotheses}\label{sec:inputs}
A \emph{primitive sum} \(A+B=C\) has positive pairwise coprime terms.
Its signature \((i,j,k)\) means that these are \(i\)-th, \(j\)-th and
\(k\)-th powers, respectively. Exponents are integers at least two.
The signature is hyperbolic when \(1/i+1/j+1/k<1\). We use the numerical
identities in Table~\ref{tab:ten}, ordered as in \cite[Table 1]{Hotta}.
Their existence and the fixed-signature statements below are classical.
The exponent of \(1\) in the first row is chosen here to be seven.
\begin{table}[htbp]
\centering\small
\caption{Ordered numerical identities and a choice of exponents.}\label{tab:ten}
\begin{tabular}{crrrc}\toprule
Row & \(A\) & \(B\) & \(C\) & \((i,j,k)\)\\\midrule
1 & \(1^7\)& \(2^3\)& \(3^2\)& \((7,3,2)\)\\
2 & \(2^5\)& \(7^2\)& \(3^4\)& \((5,2,4)\)\\
3 & \(7^3\)& \(13^2\)& \(2^9\)& \((3,2,9)\)\\
4 & \(2^7\)& \(17^3\)& \(71^2\)& \((7,3,2)\)\\
5 & \(3^5\)& \(11^4\)& \(122^2\)& \((5,4,2)\)\\
6 & \(17^7\)& \(76271^3\)& \(21063928^2\)& \((7,3,2)\)\\
7 & \(1414^3\)& \(2213459^2\)& \(65^7\)& \((3,2,7)\)\\
8 & \(9262^3\)& \(15312283^2\)& \(113^7\)& \((3,2,7)\)\\
9 & \(43^8\)& \(96222^3\)& \(30042907^2\)& \((8,3,2)\)\\
10 & \(33^8\)& \(1549034^2\)& \(15613^3\)& \((8,2,3)\)\\\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:fixed}
Consider three nonzero, pairwise coprime integers of sum zero.
Suppose the absolute values are powers with respective exponents
divisible, in some order, by \(2,3,7\), by \(2,3,8\), by \(2,3,9\),
or by \(2,4,5\). Then the absolute values occur together in a row
of Table~\ref{tab:ten}. In particular, no prime valuation exceeds nine.
\end{lemma}
\begin{proof}
Replace each power by the smaller power specified in the hypothesis,
absorbing the quotient of exponents in its base. Change all signs so
that the square is positive. In the first case the two odd exponents
absorb either sign, and we obtain \(x^2+y^3=z^7\). The nonzero
solutions of \cite[Theorem 1.1]{PSS} give rows \(1,4,6,7,8\).
In the second case the possibilities are \(x^2+y^8=z^3\) and
\(y^8+z^3=x^2\). The former gives row 10 by
\cite[Theorem 1]{B8}, the latter rows 1 and 9 by
\cite[Theorem 1.3]{B45}. For the third case write \(u^3+v^9=w^2\).
The nonzero solutions in \cite[Theorem 1.1]{B9} give rows 1 and 3.
For the last case \cite[Theorems 1.1 and 1.2]{B45} exclude
\(x^2+y^4=z^5\) and give rows 2 and 5 for \(x^2-y^4=z^5\).
All the classifications apply to coprime bases since the terms are
coprime. To check the valuation
bound, the complete factorizations of the composite bases are
\[
\begin{array}{rlrl}
122&=2\cdot61,&76271&=13\cdot5867,\\
21063928&=2^3\cdot79\cdot33329,&1414&=2\cdot7\cdot101,\\
2213459&=479\cdot4621,&65&=5\cdot13,\\
9262&=2\cdot11\cdot421,&15312283&=7\cdot53\cdot149\cdot277,\\
96222&=2\cdot3\cdot7\cdot29\cdot79,&30042907&=109\cdot275623,\\
33&=3\cdot11,&1549034&=2\cdot61\cdot12697,\\
15613&=13\cdot1201.
\end{array}
\]
Trial division up to the square root of each factor verifies primality.
The only repeated factor of a displayed base is cubed in a base
which is then squared. Its final valuation is six.
\end{proof}

The following hypotheses name precisely the further
information invoked in each conditional result.
\begin{description}
\item[\(\mathrm{B}\)] No primitive sum admits a signature in which
each exponent is at least three \cite[Theorem 1.1]{Hotta}.
\item[\(\mathrm{FC}\)] Every primitive sum of hyperbolic signature occurs,
up to interchanging summands, in Table~\ref{tab:ten}
\cite[Theorem 1.4]{Hotta}.
\item[\(\mathrm{C}_3\)] If \(a,b\) are coprime nonzero integers and
\(a^3+b^3\ne0\) has every positive prime valuation at least three,
some prime \(q\equiv1\bmod3\) satisfies
\(v_q(a^2-ab+b^2)=v_q(a^3+b^3)\in\{3,4,5\}\)
\cite[Theorem 1.2]{Hotta}.
\item[\(\mathrm{P}\)] For integers \(a,b,r,s\ge2\) with \(a^r\ne b^s\),
\(\max(a^r,b^s)<2^{160}|a^r-b^s|^{44.63}\)
\cite[Theorem 1.3]{Hotta}. The decimal denotes \(4463/100\).
\end{description}

\subsection{Local tools}
We use the Riemann--Hurwitz formula and the Hasse--Weil bound
\(\left|\#C(\mathbb F_q)-q-1\right|\le2g\sqrt q\) for smooth
projective geometrically connected curves of genus \(g\)
\cite{Stich}. In characteristic zero all ramification is tame,
and in positive characteristic we use the formula for covers of
degree prime to the characteristic. For \(f\in\mathbb Z_q[X]\)
the version of Hensel's lemma used below is that
\(v_q(f(x))>2v_q(f'(x))\) at \(x\in\mathbb Z_q\) implies a root
in \(\mathbb Z_q\) \cite{Local}. Indeed the Newton correction
has valuation strictly greater than \(v_q(f'(x))\), so the
derivative retains its valuation. Taylor expansion shows that
the excess \(v_q(f(x))-2v_q(f'(x))\) at least doubles at each
nonterminal step, giving convergence to a root.

\section{Proof strategy and dependencies}
Arrows point from inputs to conclusions. Blue citations identify
external results, red numbers refer to internal results and grey dashed frames
mark extra hypotheses. The left and right columns of the second
diagram use different global obstructions. Both constructions
require the local argument in the middle column.

\tikzset{
 ivbox/.style={draw=black!58,rounded corners=2pt,align=center,
     inner sep=3pt,text width=3.78cm,minimum height=11mm,font=\footnotesize},
 ivext/.style={ivbox,draw=blue!60!black,dashed,fill=blue!2},
 ivhyp/.style={ivbox,draw=black!70,dashed,fill=black!3},
 ivend/.style={ivbox,draw=black,thick,fill=black!4},
 ivto/.style={-{Stealth[length=1.7mm]},semithick,draw=black!82}}
\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.60cm]
\node[ivext] (a) at (0,0) {Elliptic quotient\\\cite{CM,SikBM}};
\node[ivext] (b) at (1,0) {Riemann--Roch and\\local lifting \cite{Stich,Local}};
\node[ivext] (c) at (2,0) {Odd-degree fibres\\Hilbert \cite{SerreHilbert}};
\node[ivbox] (d) at (1,-1) {Square avoidance\\Theorem~\ref{thm:dense}};
\node[ivbox] (p) at (2,-2) {Higher genus bases\\Theorem~\ref{thm:propbase}};
\draw[ivto] (d)--(p);
\node[ivend] (e) at (.5,-2) {Every genus \(g\ge2\)\\Theorem~\ref{iv:A}};
\foreach \u/\v in {b/d,c/d,d/e,a/e} \draw[ivto] (\u)--(\v);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.72cm]
\node[ivext] (a) at (0,0) {Signature \((2,3,7)\)\\\cite{PSS}};
\node[ivext] (b) at (1,0) {Local points and genus\\\cite{Local,Stich}};
\node[ivext] (c) at (2,0) {Positive signatures\\\cite{DM,BCDT,Wiles,TW,BEN,BC,AS,BCDF}};
\node[ivbox] (d) at (0,-1) {Eight branch points\\Theorem~\ref{thm:fareyhasse}};
\node[ivbox] (e) at (2,-1) {Two polynomials\\Theorem~\ref{thm:fareyhyper}, \cite{Dir}};
\node[ivend] (f) at (1,-2) {Hasse failures\\Theorem~\ref{iv:A}};
\draw[ivto] (a)--(d);\draw[ivto] (b)--(d);\draw[ivto] (b)--(e);
\draw[ivto] (c)--(e);\draw[ivto] (d)--(f);\draw[ivto] (e)--(f);
\end{tikzpicture}
\end{center}
The additional hypothesis \(\mathrm{FC}\) gives wider ranges by
Theorem~\ref{thm:farey} or direct inspection of a single triple.
The next two routes separate explicit point lists from a uniform
height bound. The latter needs only the valuations away from a
finite set of primes.

\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.76cm]
\node[ivbox] (a) at (0,0) {Fixed signatures\\Lemma~\ref{lem:fixed}};
\node[ivbox] (b) at (1,0) {Prime assignments\\Lemma~\ref{lem:assign}};
\node[ivhyp] (c) at (2,0) {Effective \(abc\)\\\eqref{iv:abchyp} in \cite{ABC}};
\node[ivbox] (d) at (.5,-1) {Diagonal criterion\\Theorem~\ref{thm:obsdiag}};
\node[ivbox] (e) at (2,-1) {Parameter heights\\Proposition~\ref{iv:abcprop}};
\node[ivbox] (h) at (0,-2) {Ten identities\\Corollary~\ref{cor:obsall}};
\node[ivbox] (i) at (1,-2) {Double covers \cite{ST}\\Corollaries~\ref{cor:obshyp}, \ref{cor:twelve}};
\node[ivend] (f) at (.5,-3) {Explicit lists\\Theorem~\ref{iv:B}};
\node[ivbox] (z) at (2,-2) {Both indices\\Corollary~\ref{cor:allpairs}};
\node[ivend] (g) at (2,-3) {All denominators\\Theorem~\ref{iv:D}};
\draw[ivto] (e)--(z);
\draw[ivto] (e.east) -- ++(1.5mm,0) |- (g.east);
\foreach \u/\v in {a/d,b/d,b/e,c/e,d/h,d/i,h/f,i/f}
 \draw[ivto] (\u)--(\v);
\end{tikzpicture}
\end{center}
The last diagram displays the independent uses of the two-cubes
assertion and the perfect-power gap estimate. The fixed-exponent
case of Theorem~\ref{iv:C} uses only the middle column.

\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.76cm]
\node[ivhyp] (a) at (0,0) {Two cubes \(\mathrm C_3\)\\\cite[Theorem 1.2]{Hotta}};
\node[ivext] (b) at (1,0) {Superelliptic bounds\\\cite[Theorems 2.1--2.3]{BEG}};
\node[ivhyp] (c) at (2,0) {Gap bound \(\mathrm P\)\\\cite[Theorem 1.3]{Hotta}};
\node[ivbox] (d) at (0,-1) {Cubic factors\\Lemma~\ref{lem:unit}, Theorem~\ref{thm:ppcubic}};
\node[ivbox] (e) at (1,-1) {One fixed exponent\\Proposition~\ref{iv:beg}};
\node[ivbox] (f) at (2,-1) {Varying exponents\\Theorem~\ref{thm:ppgap}, \cite{Mat,EG}};
\node[ivend] (g) at (0,-2) {Exceptional primes\\Proposition~\ref{iv:local}};
\node[ivend] (h) at (1.5,-2) {Effective lists\\Theorem~\ref{iv:C}};
\foreach \u/\v in {a/d,b/e,c/f,d/g,e/f,e/h,f/h}
 \draw[ivto] (\u)--(\v);
\end{tikzpicture}
\end{center}
The conclusions about rational points of the normalized cubic
covers include zeros and poles. The gap estimates, by contrast,
concern affine coordinates with the exclusions in Theorem~\ref{iv:C}.

\subsection{The prescribed field and the arithmetic over number fields}
The dyadic condition is imposed before changing the Selmer group.
The independent arithmetic argument uses a height hypothesis only for
the hyperbolic range.
\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.67cm]
\node[ivext] (a) at (0,0) {Wild inertia \cite{SerreTate}\\Lemma~\ref{iv:dyad}};
\node[ivext] (b) at (1,0) {Twists \cite{MR}\\Proposition~\ref{iv:sel}};
\node[ivbox] (c) at (2,0) {Split cubic fibre\\Theorem~\ref{thm:dense}};
\node[ivext] (d) at (0,-1) {Finite descent\\\cite[Theorem 7.1]{StollD}};
\node[ivend] (e) at (1,-1) {Prescribed \(L/K\)\\Theorem~\ref{iv:A}};
\foreach \u/\v in {a/b,b/e,c/e,d/e} \draw[ivto] (\u)--(\v);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}[x=4.76cm,y=1.67cm]
\node[ivhyp] (a) at (0,0) {Field estimate \cite{FieldABC}\\Hypothesis~\ref{iv:fieldabc}};
\node[ivbox] (b) at (1,0) {Valuation residues\\Proposition~\ref{iv:charges}};
\node[ivext] (c) at (2,0) {Ideal classes and units\\\cite{Cohen}};
\node[ivend] (d) at (0,-1) {Cubic factors\\Corollary~\ref{iv:fieldcube}};
\node[ivend] (e) at (1,-1) {Coefficient orbits\\Theorem~\ref{iv:E}};
\node[ivext] (f) at (2,-1) {Low signatures \cite{BEG}\\Proposition~\ref{iv:low}};
\foreach \u/\v in {a/b,a/d,b/e,c/e,c/f} \draw[ivto] (\u)--(\v);
\end{tikzpicture}
\end{center}
\section{Simultaneous contacts and failures of the Hasse principle}
\label{sec:farey}
We first separate the obstruction on the base line from the construction
of curves with small-degree closed points. All linear forms used to
transfer divisibility have determinant of absolute value one with their
partner. This controls primes dividing a radical degree as well.

\subsection{An obstruction from two adjacent triples}
Let \(\mathcal T\) consist of the ratios \(-A/B\) obtained by permuting
the entries of signed triples \((a,b,-c)\), where \(a+b=c\) is a row of
Table~\ref{tab:ten}. The following finite observation is independent of
the completeness of that table.

\begin{equation}\label{eq:fareyempty}
             |\mathcal T|=60,\qquad
             \mathcal T\cap(1+\mathcal T)=\varnothing .
\end{equation}
Indeed for each triple \(a+b=c\) the six fractions are
\(-a/b,-b/a,a/c,b/c,c/a,c/b\), all reduced. Group them by
positive denominator. A pair at distance one has numerators
differing by that denominator. Each denominator occurs exactly
twice, since the thirty entries of the ten triples are distinct.
At denominator \(c\) the difference is \(|a-b|<c\).
At denominator \(a\) it is \(c+b>a\), and at denominator \(b\)
it is \(c+a>b\). This also proves distinctness.

For a primitive integral linear form \(L\) on \(\mathbb P^1\),
say it has weight \(e\) at a primitive integral representative if
its value is zero or its absolute value is an \(e\)-th power.
This does not depend on the sign of the representative.
One way to certify the condition is to impose
\[
                  U^e=\pm L/L'
\]
with integral linear forms satisfying \(|\det(L,L')|=1\).
Their two values are coprime at every primitive representative,
so when both are nonzero every valuation of each is divisible by
\(e\). At a zero or pole the other value is a unit up to sign.
This proves the weight assertion for both forms at every rational
point of the smooth projective cover, also after any further cover.
A determinant \(D\ne0\) only gives this argument outside the primes
of \(D\). Those primes cannot in general be ignored.

\begin{theorem}\label{thm:farey}
Assume \(\mathrm{FC}\).
Let \(L,M\) be integral linear forms with determinant \(\pm1\).
Suppose every rational point of a curve mapping to \(\mathbb P^1\)
has respective weights \(i,j,k,l\ge2\) on
\(L,M,L-M,L-2M\), with
\[
              i^{-1}+j^{-1}+k^{-1}<1,\qquad
              k^{-1}+j^{-1}+l^{-1}<1 .
\]
Then every such point lies above \(L/M=1\) or \(\infty\).
\end{theorem}
\begin{proof}
Write \(a=L,\ b=M\) at the image. They are coprime.
If all four entries are nonzero, consider the signed triples \((a,-b,b-a)\) and
\((a-b,-b,2b-a)\). After changing global signs and permuting,
each is a primitive positive power identity. Thus \(a/b\)
and \(a/b-1\) both belong to \(\mathcal T\), contradicting
\eqref{eq:fareyempty}. If \(a=0\) or \(a=2b\), the opposite end
has absolute value two, which cannot have its required weight.
\end{proof}

For instance, a chain of three such hyperbolic triples on
\(L,M,L-M,L-2M,L-3M\) forces \(M=0\), by applying the theorem
also to \(L-M,M\). The two-triple result needs no upper bound
on the degree or genus of the source. An unrelated twist of a
single radical can change the weight test at its prime divisors.

\subsection{Cyclic covers of index one with eight branch points}
We now arrange local solubility at every place while
prescribing index one. Fix coprime integers \(m,n\ge5\), both
prime to six, put \(N=6mn\), and take integers \(P,Q\ge2\).
Use the smooth projective model of the four equations
\begin{equation}\label{eq:fareycurve}
\begin{aligned}
 u^m&=\frac{t}{P^m t+1},&
 v^2&=\frac{t-1}{2t-1},\\
 w^n&=\frac{t-2}{Q^n(t-2)+1},&
 z^3&=\frac{1}{t-9}.
\end{aligned}
\end{equation}
\begin{theorem}\label{thm:fareyhasse}
The curve \eqref{eq:fareycurve} is geometrically integral and
geometrically cyclic of degree \(N\) over the \(t\)-line, with
\[
                     g=1+13mn-6m-6n.
\]
It has index one. If \(P,Q\) are divisible by every prime
at most \((2g+8N+1)^2\), the curve has points over every
completion of \(\mathbb Q\). Under \(\mathrm{FC}\) it has no rational point. If
\(7\mid mn\) the exclusion holds unconditionally.
For each allowed pair varying \(P\) gives infinitely many geometric
isomorphism classes.
\end{theorem}
\begin{proof}
\textit{Degree and branch divisor.}
Over \(\overline{\mathbb Q}(t)\) each radicand is a fractional
linear function with a simple zero and pole. At a simple zero the
valuation of its \(e\)-th root, normalized on the base, is \(1/e\).
Thus the ramification index is at least \(e\) and the degree at
most \(e\), proving equality. Replacing the root by its inverse
gives the pole calculation. Elsewhere a unit admits \(e\) distinct
roots in the geometric completed local ring by simple-root lifting.
The groups of \(e\)-th roots of unity act transitively on each
generic fibre. The compositum has degree divisible by each of
\(m,2,n,3\), hence by their product \(N\), and has degree at most
\(N\) by the tower formula. Its geometric group is therefore the
full product of these cyclic groups, cyclic by coprimality.
Equivalently \(uvwz\) is a primitive generator whose \(N\)-th
power is the product of the right hand sides raised to \(N/m\),
\(N/2,N/n,N/3\), respectively. The eight branch points
\[
          0,-P^{-m},1,1/2,2,2-Q^{-n},\infty,9
\]
are distinct since \(-P^{-m}<0\) and \(1<2-Q^{-n}<2\).
Over a mark of index \(e\) there are \(N/e\) points, each with
different exponent \(e-1\). Riemann--Hurwitz \cite{Stich} gives
\[
 2g-2=N\left(-2+2\sum_{e\in\{m,2,n,3\}}(1-1/e)\right)
      =26mn-12m-12n.
\]

\paragraph{Index and the real place.}

Over infinity, the first three right hand sides have values
\(P^{-m},1/2,Q^{-n}\), and the fourth vanishes simply.
In the coordinate \(s=1/t\) the last equation is
\(z^3=s/(1-9s)\), smooth at \(s=z=0\) by its derivative in \(s\).
Taking \(u=1/P,w=1/Q\) leaves \(v^2=1/2\), which gives a point
of degree two. At \(t=1\), the second cover
ramifies, \(z=-1/2\), and the two remaining values are
\(1/(1+P^m)\) and \(1/(Q^n-1)\). Successively choosing
an irreducible odd-degree factor of each odd-degree binomial
gives a point over an extension of odd degree. Its closed point
degree divides that odd degree. Together with the point of degree
two this proves the index assertion. The odd-degree field has a
real embedding, giving a real point. The use of the
displayed coordinates at these fibres is justified because
only one component ramifies there.

\paragraph{Finite places.}
For a prime \(q\le(2g+8N+1)^2\) use \(t=1\) again.
The first radicand is congruent to \(1\) modulo \(q^m\),
and the third to \(-1\) modulo \(q^n\). Explicitly, their differences from the proposed powers are
\[
  (1+P^m)^{-1}-1=\frac{-P^m}{1+P^m},\qquad
  (Q^n-1)^{-1}+1=\frac{Q^n}{Q^n-1}.
\]
For \(e=m,n\), if \(i=v_q(e)>0\), then \(q\ge5\) and
\(e\ge5^i>2i\). The same strict inequality holds for \(i=0\).
The binomial derivatives at \(1,-1\) have valuations \(v_q(m)\)
and \(v_q(n)\). Hensel's lemma \cite{Local} supplies both roots.
The values \(v=0,z=-1/2\) are exact in \(\mathbb Q_q\), including
when \(q=2\). 

At a larger prime \(q\) the four pairs
of forms remain individually unimodular, even if points from
different pairs coincide. The reduced covers are tame, each of
the indicated degree by its simple zero. Coprimality again gives
geometric connectedness of the normalized product. Its genus
is at most \(g\), since a collision changes the sum of the
contributions \(1-1/e_i\) at the coinciding marks to
\(1-1/\prod e_i\), which is no larger. Indeed the local index must be divisible
by every colliding index and divides their product because all
other radicals split over the geometric completion. For two
indices \(a,b\) the decrease is
\((1-1/a)(1-1/b)\ge0\), and induction deals with larger collisions.
The normalized curve has at most \(8N\) geometric points over the
marks. Since \(\sqrt q>2g+8N+1\),
\[
 q+1-2g\sqrt q =1+\sqrt q(\sqrt q-2g)>8N.
\]
Hasse--Weil \cite{Stich} now gives a rational point of the reduced
curve away from the marks. Each radical is then a unit and its exponent is prime
to \(q\), so it lifts over any integral local lift of the base
point in a suitable chart.

\paragraph{The global obstruction.}
For a rational point write \(t=[a:b]\) in primitive coordinates.
The pairs of linear forms are
\[
 (a,P^m a+b),\quad(a-b,2a-b),\quad
 (a-2b,Q^n(a-2b)+b),\quad (b,a-9b).
\]
The determinants are \(1,1,1,-1\), respectively. Thus they give weights \(m,3,2,n\) on \(a,b,a-b,a-2b\).
When \(m,n\ge7\), under \(\mathrm{FC}\), Theorem~\ref{thm:farey} leaves \(1,\infty\).
The former is excluded because \(P^m+1\) lies strictly between
consecutive \(m\)-th powers, and the latter by the value \(1/2\).

For the remaining arguments the boundary values \(0,2\)
are excluded by the weight of the opposite endpoint, as in the proof
of Theorem~\ref{thm:farey}, and \(1,\infty\) by the same fibre checks
just made. Interchanging \((a,b)\) with \((a-2b,-b)\) preserves
\(a-b\) and exchanges the two endpoint weights. This formal symmetry
of the four integers suffices, without an automorphism of the cover.
If \(7\mid mn\), take the endpoint divisible in weight by seven first,
and change both signs so that \(a-b=x^2\). Write \(a=z_0^7,\ b=y^3\).
The values in \cite[Theorem 1.1]{PSS} give the following obstructions
\[
\begin{array}{c|rrrrr}
 (y,z_0)&(-2,1)&(-17,2)&(1414,65)&(9262,113)&(-76271,17)\\\hline
 q&17&2&3&3&3\\
 v_q(z_0^7-2y^3)&1&1&3&1&1
\end{array}
\]
by direct substitution. Each valuation is smaller than the
other endpoint weight, at least five. This proves the unconditional case.

Under \(\mathrm{FC}\), it remains to consider pairs with an exponent
five and neither exponent divisible by seven. The larger exponent is
at least eleven, since they are coprime and prime to six. Place it
first. The triple \(a,-b,b-a\) is hyperbolic, and the table forces
\(|a|=1\) by the valuation bound. Again take \(a-b=x^2\).
The only row with a unit is \(1+8=9\), so \(a=1,\ b=-8\) because
\(b\) is a cube. Then \(a-2b=17\) fails the other weight.

\paragraph{Geometric variation.}
Fix \(Q\) and vary \(P\). The cross ratio of
\(0,1,\infty,-P^{-m}\) takes infinitely many values.
Each unordered branch set has only finitely many cross ratios.
A fixed smooth projective source \(C\) of genus at least two has
finite automorphism group. Indeed the very ample system
\(\lvert3K_C\rvert\) realizes it as a closed subgroup of a projective
linear group. Its Lie algebra \(H^0(C,T_C)\) vanishes since
\(\deg T_C=2-2g<0\). There are consequently only finitely many
cyclic subgroups. Each has one quotient map up to an isomorphism of
the target, which for a rational quotient preserves cross ratios. This proves the last assertion.
\end{proof}

\subsection{A two-polynomial construction}
A second family can be constructed with just two polynomials.
The radical degree may remain fixed while the genus tends to infinity.
Here odd radical degree makes the index particularly simple.

\begin{theorem}\label{thm:fareyhyper}
Fix an even integer \(d\ge4\) and \(r\ge2\). Suppose
at least one of the following conditions holds
\[
  \gcd(d,r)>1,\qquad 4\mid d,\qquad 6\mid d,\qquad
  \gcd(r,3\cdot5\cdot7\cdot11\cdot13)>1.
\]
Under either \(\mathrm{B}\) or \(\mathrm{FC}\) one may drop this disjunction.
Write \(h=(r-1)(d-1)\) and fix a prime \(s>4h^2\).
Choose a prime \(\ell>4h^2\) satisfying
\[
   \ell\equiv 1+s\pmod {s^2},\qquad
   \ell\equiv1\pmod {q^{2v_q(r)+3}}\quad
       \text{for every prime }q\le4h^2.
\]
The smooth projective curve with equation
\[
              V^r=\frac{U^d+1}{\ell U^d+\ell-1}
\]
has genus \(h\) and points over every completion of \(\mathbb Q\),
but no rational point. If \(r\) is odd, the index is one.
For each pair \(d,r\) these curves represent
infinitely many geometric isomorphism classes. In particular \(r=2\)
gives examples in every odd genus at least three, with model
\[
                Y^2=(U^d+1)(\ell U^d+\ell-1).
\]
\end{theorem}
\begin{proof}
The right hand side has \(2d\) distinct simple zeros and poles
in total. A simple zero already forces geometric degree \(r\),
and Riemann--Hurwitz gives \(2h-2=-2r+2d(r-1)\).
For odd \(r\), the fibre of the degree \(r\) projection at infinity
is a rational divisor of degree \(r\). Write \(d=2^j c\) with \(c\)
odd. The roots of \(U^{2^j}+1\) are among the roots of \(U^d+1\),
and each has a unique point above it by total ramification. Their
reduced inverse image gives a rational divisor of degree \(2^j\),
coprime to \(r\). This proves the index assertion.

At \(U=0,\infty\) the respective values are \(1/(\ell-1),1/\ell\).
Neither is a rational \(r\)-th power since
\(v_s(\ell-1)=v_\ell(\ell)=1\).
For \(U=A/B\) with \(A,B\) coprime nonzero integers the fraction
has positive numerator \(A^d+B^d\) and positive denominator
\(\ell(A^d+B^d)-B^d\). Their gcd is \(\gcd(A^d+B^d,B^d)=1\).
Hence a rational lift forces \(A^d+B^d=C^r\) for a positive integer
\(C\). If \(r\) is even, the right hand side is a square, contradicting
\cite[Main Theorem (2)]{DM} for exponent \(d\). If \(3\mid r\),
it is a cube, contradicting \cite[Main Theorem (3)]{DM} using
modularity \cite{BCDT}. In both cases the bases are coprime, nonzero
and cannot all be units since \(C^r\ge2\). If some odd prime \(p\)
divides both \(d\) and \(r\), apply Fermat's last theorem
\cite{Wiles,TW} to \((|A|^{d/p},|B|^{d/p},C^{r/p})\).

Suppose now \(r\ge5\) is prime to six. If \(4\mid d\), write
\((|A|^{d/4})^4+(|B|^{d/2})^2=C^r\), contrary to the first
assertion of Bennett--Ellenberg--Ng \cite[Theorem 1]{BEN}.
If \(6\mid d\), use \((|A|^{d/2})^2+(|B|^{d/6})^6=C^r\)
and Bennett--Chen \cite[Theorem 1]{BC}. In each case both bases
are positive and coprime. Otherwise \(d/2>1\) is prime to six.
Let \(\lambda\ge5\) be a prime factor of \(d/2\). For
\(p\in\{5,7,11,13\}\) dividing \(r\) one would obtain
\[
 \left(|A|^{d/(2\lambda)}\right)^{2\lambda}+
 \left(|B|^{d/(2\lambda)}\right)^{2\lambda}=(C^{r/p})^p.
\]
The bases give a nontrivial primitive solution. Anni and Siksek
\cite[Theorem 1.1]{AS} exclude it, with the restriction at
\(p=13,\lambda=7\) removed by \cite[Corollary 8.2]{BCDF}.
For the remaining pairs we have \(d,r\ge3\), so
\(\mathrm B\) alone excludes the primitive sum. Alternatively
\(2/d+1/r<1\) for all these pairs.
In Table~\ref{tab:ten} the only row with both summands square is
row 10. Its second summand has 2-adic valuation two and cannot be
a \(d\)-th power. Thus \(\mathrm{FC}\) suffices in that range.

For the local argument the real fibre at infinity has a point.
At primes \(q\le4h^2\), Hensel's lemma at \(1\) applied to
\(X^r-\ell\) gives a point over infinity. The same proof works
if \(q>4h^2\) divides \(\ell-1\), since then \(q\nmid r\).
At \(q=\ell\), the fibre at zero has radicand congruent to \(-1\).
For even \(r\) one needs \(-1\) to be an \(r\)-th power in
\(\mathbb F_\ell\). This holds because \(2r\mid\ell-1\) by the
small-prime congruences. More explicitly, each prime \(p\mid2r\)
is at most \(4h^2\) and \(v_p(2r)\le2v_p(r)+3\). If \(\xi\)
generates the multiplicative group, then
\((\xi^{(\ell-1)/(2r)})^r=-1\).
For odd \(r\) the root \(-1\) suffices.
In either case Hensel's lemma lifts a simple root.
Here \(q=\ell>4h^2\ge\max(r,d)\), so the derivative is a unit.
At all remaining primes the branch divisor has distinct reduction
and \(q\nmid rd\). Indeed, set \(F=U^d+1,\ G=\ell F-1\).
Their reductions share no root. Neither vanishes at zero, and
\(F'=dU^{d-1}, G'=\ell F'\) have no further zeros.
Use \(GV^r-F=0\) on \(G\ne0\) and
\(F(1/V)^r-G=0\) on \(F\ne0\).
At the zero and pole the derivative in \(U\) is a unit, and
at every other finite point the radical derivative is a unit.
In the coordinate \(s'=1/U\) the equation is
\[
     (\ell+(\ell-1)(s')^d)V^r=1+(s')^d .
\]
Both sides have unit coefficients at \(s'=0\), and \(q\nmid r\).
These finite charts over the projective line give a smooth
proper model. A simple zero still forces degree \(r\) geometrically,
and the genus remains \(h\) by the same ramification formula. The Hasse--Weil bound now gives
a smooth point since \(q>4h^2\), and that point lifts.

The Chinese remainder theorem and Dirichlet's theorem \cite{Dir} give
infinitely many primes in the stated progression, since all moduli
are coprime in pairs and the prescribed residues are units. Fix three of
the roots of \(U^d=-1\). The cross ratios formed with a fourth
mark satisfying \(U^d=-1+1/\ell\) take infinitely many values.
The finite automorphism group argument of
Theorem~\ref{thm:fareyhasse} applies again. Together these two
constructions prove the cyclic assertions of Theorem~\ref{iv:A}.
\end{proof}

\paragraph{An example with small coefficients.}
The congruences are sufficient. For \(r=2,d=4,\ell=41\)
the genus-three curve
\[
                    Y^2=(U^4+1)(41U^4+40)
\]
already works. The global argument uses only that \(40,41\)
are nonsquares. At \(2,5\) use infinity, where \(41\)
is a local square. For the remaining odd primes below \(37\)
the following inputs make the right hand side a nonzero square
modulo the indicated prime, so Hensel's lemma applies.
\[
\begin{array}{c|rrrrrrrrr}
q&3&7&11&13&17&19&23&29&31\\\hline
U&0&1&4&0&1&3&1&4&0
\end{array}
\]
At \(41\) use \(U=0\) since \(-1\) is a square modulo \(41\).
All remaining finite primes have good reduction and exceed
\(4h^2=36\). A real point exists above zero.

\section{Dense families of double covers}\label{sec:dense}
In this section \(K\) is a number field. For a divisor \(D\) on a
curve, \(L(D)\) denotes the space of rational functions with
\(\operatorname{div}(f)+D\ge0\), together with zero. We construct
double covers with a specified quadratic fibre and a split fibre at
one odd-degree point. For local solubility an integral family must also
control primes where the branch divisor acquires multiple points.
We will avoid only the much smaller locus where the entire reduced
function becomes a square over the algebraic closure.

\begin{theorem}\label{thm:dense}
Let \(E/K\) be an elliptic curve with \(E(K)\) finite. Take either
\begin{itemize}
\item \(s\ge2\) and any closed point \(T\) of odd degree
\(3\le d\le 2s-1\), or
\item \(s=1\), \(E(K)=\{O\}\) and \(T=E[2]\setminus\{O\}\), of degree \(d=3\).
\end{itemize}
There is a Zariski dense set of reduced divisors
\(B\in |2sO|\), defined over \(K\), for which a double cover
\(\phi:C\to E\) with branch divisor \(B\) satisfies
\[
 \begin{gathered}
 g(C)=s+1,\qquad C(K)=\varnothing,\qquad
 C(K_v)\ne\varnothing\quad\text{at every place }v,\\
 \deg \phi^{-1}(O)=2\quad\text{with irreducible fibre},\qquad
 \phi^{-1}(T)\simeq T\amalg T.
 \end{gathered}
\]
In particular \(\operatorname{ind}(C)=1\), and infinitely many geometric
isomorphism classes of sources occur. If the Tate--Shafarevich
group of \(E/K\) is finite, the Brauer--Manin set of each such
\(C\) is empty.
\end{theorem}

\begin{proof}
Write \(E:y^2=P(x)=x^3+ax+b\) in short Weierstrass form.
In the second case \(P\) is irreducible because a root
would give a nonidentity rational point. In the first case
points \(T\) of the indicated degrees exist. Indeed the function
\(x^{(d-3)/2}y\) has a single pole of order \(d\) at \(O\), so
Hilbert irreducibility over number fields \cite{SerreHilbert}
gives irreducible degree-\(d\) fibres above infinitely many
\(K\)-values. Write \(K[T]\) for the residue field.
At \(O\), in the parameter
\(-x/y\), the pole orders of \(x,y\) are two and three and
the leading coefficient of \(x\) is one. Hence
\[
 V_s=L(2sO)=
 \langle 1,x,\ldots,x^s, y,xy,\ldots,x^{s-2}y\rangle_K,
 \qquad \dim V_s=2s ,
\]
omitting the terms in \(y\) for \(s=1\). Indeed the pole orders
are distinct and Riemann--Roch on the genus-one curve gives the
stated dimension.

\paragraph{Fibre conditions.}
Seek \(f\in V_s\) with nonsquare coefficient \(c\in K^\times\)
of \(x^s\), with \(f|_T\) a nonzero square and with
\(B=\operatorname{div}(f)+2sO\) reduced. The coefficient condition
forces a pole of order exactly \(2s\), so all the \(2s\) zeros
are finite and simple. The normalization of \(z^2=f\) is
geometrically integral because a simple zero excludes a geometric
square. It is ramified at the zeros alone, so
\(2g(C)-2=2s\). At \(O\), multiplying \(z\) by the \(s\)-th
power of the parameter gives the separable residue equation
\(Z^2=c\). Thus there is no rational lift
of \(O\). We will also arrange \(f(Q)\in K^\times\setminus
K^{\times2}\) for all other \(Q\in E(K)\), excluding every
rational point. The two lifts of \(T\) have degree \(d\).
Subtracting \((d-1)/2\) copies of the quadratic point from one
of them gives a rational divisor of degree one. Every real
place admits a real extension to \(K[T]\) by oddness. This
also settles all archimedean places.

\paragraph{A local criterion allowing collisions.}
At a finite place of odd residue characteristic and good reduction
of the displayed equation let \(k\) be the residue field and
\(q=\#k\). Suppose \(f\) has integral coefficients in the given
basis and
\begin{equation}\label{eq:largeq}
 q+1-2(s+1)\sqrt q>4s+2.
\end{equation}
If the reduction \(\bar f\) is nonzero and is not a square in
\(\bar k(E)\), then the normalized double cover over \(k\) is
geometrically integral. Its finite zeros have total multiplicity
at most \(2s\). The pole at \(O\) can add one branch point only if
its order is odd, hence at most \(2s-1\). Thus the total branch
degree is at most \(2s\), even if some zeros coalesce. By
Riemann--Hurwitz its genus is at most \(s+1\). At most \(4s+2\)
geometric points lie over the zeros and \(O\) together.
Hasse--Weil and \eqref{eq:largeq} leave a \(k\)-point off these
fibres. Lift its image by smoothness of \(E\), then lift the
nonzero square root by Hensel's lemma. If instead \(\bar f\) is a
nonzero square in \(k(E)\), the same conclusion follows by choosing
a point of \(E(k)\) off the zeros and \(O\). We make no such
assertion for a nonsquare constant times a square.

\paragraph{The case \(s\ge2\).}
Restriction to \(T\) is surjective since
\(W=L(2sO-T)\) has dimension \(2s-d\) by Riemann--Roch in
positive degree. Choose a \(K\)-linear section
\(j:K[T]\to V_s\) of this restriction with \(j(1)=1\). The map
\[
 \Phi:K[T]\oplus W\longrightarrow V_s,\qquad
 (R,w)\longmapsto j(R^2)+w
\]
between affine spaces of dimension \(2s\) is finite and surjective
as a morphism. After extending scalars to an algebraic closure
the first factor is coordinatewise squaring in \(d\) variables,
and the other factor is unchanged. Surjectivity here is geometric.

The geometric squares in \(V_s\), including zero, form a closed
cone \(Z\) of dimension at most \(s\). Indeed any square root
has its poles bounded by \(sO\) and hence lies in the
\(s\)-dimensional space \(L(sO)\). The image of its projectivization
by \([h]\mapsto[h^2]\) is closed by properness, and its affine
cone is exactly \(Z\). Thus \(\Phi^{-1}(Z)\) has dimension at
most \(s\). Put \(p_0=(1,0)\), so \(\Phi(p_0)=1\).
Directions of lines through \(p_0\) meeting \(\Phi^{-1}(Z)\)
elsewhere form a subset whose closure in \(\mathbb P^{2s-1}\)
has dimension at most \(s\), by projecting away from \(p_0\).
The strict inequality \(s<2s-1\) now matters.

Choose a direction \((R,w)\) outside this closure and put
\[
 f_t=\Phi(1+tR,tw)=1+t\bigl(2j(R)+w\bigr)+t^2 j(R^2).
\]
Require that the coefficient of \(x^s\) in \(2j(R)+w\) be
nonzero, possible since \((R,w)\mapsto 2j(R)+w\) is an isomorphism.
For each \(Q\in E(K)\setminus\{O\}\) require in addition that
\[
 f_t(Q)=1+\lambda_Q t+\mu_Q t^2,\qquad
 \lambda_Q^2-4\mu_Q\ne0.
\]
To see this is a nonempty open condition, first suppose some
\(w\in W\) has \(w(Q)\ne0\). Take \(R=0\) to exhibit a direction.
Otherwise put \(\ell(r)=j(r)(Q)\), so \(\ell(1)=1\). If the
discriminant vanished identically, we would have
\(\ell(r^2)=\ell(r)^2\) for every \(r\). Polarization gives
\(\ell(ru)=\ell(r)\ell(u)\), impossible for a unital
\(K\)-algebra homomorphism from a degree-\(d>1\) field to \(K\).
There are only finitely many such open conditions.
We also require reduced zero divisor and nonvanishing on \(T\)
for general \(t\). These are nonempty open conditions in \(V_s\)
as witnessed by a polynomial in \(x\) with \(s\) distinct roots
away from the roots of \(P\) and the abscissas of \(T\). The locus of nonreduced zero divisors
is closed by the projective incidence of a section and a point where
its first jet vanishes. Pulling back by \(\Phi\) and varying the
direction gives a nonempty open choice, since the lines through
\(p_0\) fill the parameter space. This remains true if we impose
any further nonempty Zariski open condition on the section. An
infinite field has Zariski dense rational points in affine space,
so the direction may be taken over \(K\).

To make the control of primes uniform in \(t\), take the basis of
\(L(sO)\) consisting of the displayed monomials of pole order
at most \(s\). With variable coefficients for \(h\) in this basis
the equations
\[
                  h^2=f_t,\qquad tu=1
\]
are finitely many polynomial equations over \(K\) after replacing
\(y^2\) by \(P(x)\) and comparing basis coefficients. They
have no geometric solution by our choice of direction. The
Nullstellensatz gives a polynomial combination equal to one
over \(K\) (an identity over an extension descends by linear
algebra). Invert finitely many primes to make that identity and
all the coefficients integral. Outside these primes, places of
bad reduction of the equation, dyadic places and places failing
\eqref{eq:largeq}, this proves the following. If \(t\) is integral
and its reduction is nonzero, \(\bar f_t\) is neither zero nor
a geometric square, since the same pole-order basis works over
the residue field. At \(t\equiv0\) we have \(\bar f_t=1\).
The local criterion covers both possibilities.

At each excluded finite place fix a local point of \(E\) away from
\(O\), available in a punctured parameter neighbourhood of \(O\).
At this point \(f_t\to1\) as \(t\to0\), so all sufficiently
divisible \(t\) give a nonzero local square. Choose another finite
prime where the linear term of the leading coefficient is a unit
and its quadratic term is integral. Require valuation one of \(t\)
at this prime. The leading coefficient then also has valuation
one, so is a nonsquare.

For each \(Q\in E(K)\setminus\{O\}\) select a fresh good prime where \(f_t(Q)\)
has a simple root as a polynomial in \(t\). Here is an elementary
justification. Given any finite forbidden list containing denominator
primes and those of bad degree or discriminant for this polynomial,
take a positive integer \(M\) so divisible that the nonconstant
coefficients of \(f_{Mu}(Q)\) are integral and vanish modulo every
prime on the list. Its norm to \(\mathbb Q\) at integers \(u\)
is a nonconstant polynomial with absolute value exceeding one for
large \(u\). Hence a prime outside the list divides such a value
in \(K\), giving the required simple root modulo that prime.
Choose a lift modulo its square that gives valuation exactly one,
possible by the nonzero derivative. Then \(f_t(Q)\) is not a
square in \(K\). The Chinese remainder theorem in the
ring of integers of \(K\) leaves infinitely many integral \(t\)
satisfying all these conditions, and only finitely many exceptions
to the open conditions on the chosen line. Since we could prescribe
any further nonempty open condition, the resulting divisors are
Zariski dense in \(|2sO|\).

\paragraph{The pencil \(s=1\).}
For a parameter \(v\in K\) put
\[
 R_v=x^2+vx+(a-v^2)/2,\qquad
 f_v=-P(v)x+(a-v^2)^2/4-2bv.
\]
Expanding and using \(x^3=-ax-b\) gives \(R_v^2\equiv f_v\pmod P\).
The linear polynomial \(f_v\) has nonzero slope since \(P\) is
irreducible, so its root is not a root of \(P\) and its two
zeros on \(E\) are simple. The root is nonconstant in \(v\)
by the degrees four and three in the quotient defining it.

At a good odd place satisfying \eqref{eq:largeq} with \(a,b,v\)
integral, a reduction with nonzero slope has at least one simple
zero on \(E\) unless its root is a root of \(\bar P\).
Even in that case it cannot be a geometric square, since its
square root would have a single simple pole at \(O\) and
\(L(O)\) consists of constants. If the slope vanishes modulo the
prime, the constant is nonzero, since the monic quadratic
\(\bar R_v\) cannot vanish at the three distinct roots of
\(\bar P\). That constant is a square in the cubic residue
algebra and hence in \(k\) by taking norms. The local criterion
applies. At a place with \(a,b\) integral, odd residue
characteristic and \(v\) of negative valuation, the coefficients
of \(4f_v/v^4\) are integral and reduce to the constant one.
At the finitely many excluded places, evaluate at fixed local
affine points and require \(v\) of sufficiently negative valuation,
so \(4f_v/v^4\) takes a value sufficiently close to one there.
Finally at one other good prime require valuation \(-1\) of
\(v\). The coefficient \(-P(v)\) then has valuation \(-3\).
Weak approximation gives infinitely many such \(v\), hence a
dense set of divisors in the pencil.

\paragraph{Isomorphisms and the Brauer group.}
A fixed geometric source of genus at least two has finite automorphism
group, as in the tricanonical argument in
Theorem~\ref{thm:fareyhasse}. Each degree-two map gives an involution.
For a fixed involution the maps differ by automorphisms of \(E\).
These are translations composed with elements of the finite group
\(\operatorname{Aut}(E,O)\). A translation by \(Q\) preserving
the linear equivalence class of \(2sO\) must satisfy \(2sQ=O\)
by the identification of \(E\) with \(\operatorname{Pic}^0(E)\).
Hence only finitely many branch divisors in our system can arise
from that source. Finally Siksek's theorem
\cite[Theorem 1.2]{SikBM} applies when the Tate--Shafarevich group
is finite, since \(E(K)\) is finite, the degree is \(2<6\) and
\(C(K)\) is empty.
\end{proof}

\begin{proof}[Proof of the elliptic assertion of Theorem~\ref{iv:A}]
For \(E:y^2=x^3-392\), Coray and Manoil
\cite[Proposition 4.6, p.~183]{CM} record \(E(\mathbb Q)=\{O\}\),
and Siksek \cite[Section 2]{SikBM} establishes finiteness of
its Tate--Shafarevich group using analytic rank zero. Apply
Theorem~\ref{thm:dense} with \(s=g-1\) and \(T=E[2]\setminus\{O\}\). The cubic field of \(T\)
is \(\mathbb Q(\sqrt[3]{392})=\mathbb Q(\sqrt[3]{7})\),
since \(392=2^3\cdot7^2\). The parameter \(v=0\) of the pencil
gives \(z^2=392x\), hence \(x=2(z/28)^2\), recovering
the original genus-two curve after setting \(y=2s'\).
For \(g=0\) or \(1\), a rational divisor of degree one is
linearly equivalent to an effective divisor by Riemann--Roch.
Thus the lower genus threshold is sharp.
\end{proof}

\subsection{A prescribed cubic extension and a dyadic obstruction}

We first impose the local condition needed for descent. Throughout this
subsection \(\operatorname{Sel}_{n}(E/K)\) denotes the subgroup of
\(H^1(K,E[n])\) cut out by the local Kummer images of \(E(K_v)/nE(K_v)\).

\begin{lemma}\label{iv:dyad}
Let \(F\) be a finite extension of \(\mathbb Q_2\).
Every elliptic curve over \(F\) has a quadratic twist, possibly the
trivial one, with no nonzero \(F\)-rational point of odd finite order.
\end{lemma}
\begin{proof}
First assume potentially good reduction. Wild inertia has finite
\(2\)-group image on the \(3\)-adic Tate module, by the inertia
criterion of Serre and Tate \cite[Theorem 2]{SerreTate}. If this image
is trivial, twist by a ramified quadratic character, for instance the
one given by a square root of a uniformizer. Its restriction to wild
inertia is nontrivial since tame inertia has pro-odd order. After
this choice the image is nontrivial. It lies in
\(\operatorname{SL}_2(\mathbb Z_3)\) by the Weil pairing, as roots
of unity of odd order are unramified. A nontrivial finite \(2\)-group
contains an involution. An involution in this special linear group is
diagonalizable in characteristic zero with both eigenvalues \(-1\).
Choose an inertia element inducing this involution. By
\cite[Theorem 2]{SerreTate} its characteristic polynomial is
\((T+1)^2\) on every odd-adic Tate module. Thus the determinant
of its difference from the identity is \(4\), a unit at every odd
prime, which excludes rational odd torsion.

In the potentially multiplicative case a quadratic twist is a split
Tate curve \cite[Chapter V]{SilAdv}. Its representation on every
odd-adic Tate module has diagonal characters the cyclotomic and
trivial characters, by the Tate parameterization. Twist this curve
again by a ramified quadratic character. An inertia element on which
the character is \(-1\) gives the same determinant \(4\). The product
of the two characters is still quadratic or trivial.
\end{proof}

\begin{proposition}\label{iv:sel}
For any cubic field extension \(L/K\) of number fields and any
place \(w\mid2\) of \(K\), there is an elliptic curve \(E/K\) with
\[
 E[2]\setminus\{O\}\simeq\operatorname{Spec} L,\qquad
 \operatorname{Sel}_{2}(E/K)=0,\qquad E(K)=\{O\},
 \qquad \bigcap_{j\ge1}2^jE(K_w)=\{O\}.
\]
\end{proposition}
\begin{proof}
Choose a prime \(\mathfrak q\nmid6\) splitting completely in the
normal closure of \(L/K\) by Chebotarev \cite{Neuk}. In the three
components at \(\mathfrak q\) choose an integral element
\(\theta\in L\) with residues \(0,\pi,1\) modulo \(\pi^2\), where
\(\pi\) is a uniformizer at \(\mathfrak q\). This is possible by
the Chinese remainder theorem. The residues show that
\(\theta\notin K\), so it generates \(L\). For its monic minimal
polynomial \(P\), the curve \(E_0:y^2=P(x)\) has the required
nonzero two-torsion scheme. The discriminant of \(P\) has valuation
two at \(\mathfrak q\), and the reduced cubic is \(x^2(x-1)\).
Thus \(c_4\) is a unit and the reduction is multiplicative.
Quadratic twisting fixes the two-torsion scheme because negation acts
trivially there. By weak approximation we may realize the twist of
Lemma~\ref{iv:dyad} at \(w\) while keeping the trivial twist at
\(\mathfrak q\), since local square classes are open.

Write \(d_2\) for the dimension of the \(2\)-Selmer group.
If \(d_2\) is odd, use \cite[Proposition 5.3]{MR} to change its
parity, with distinguished place \(v_0=\mathfrak q\). The proof there
chooses the twisting parameter to be a square at all places dividing
\(2\Delta\infty\) other than \(v_0\), where \(\Delta\) is an integral
Weierstrass discriminant. In particular the twist is trivial at \(w\).
Now apply \cite[Proposition 5.2]{MR} repeatedly, decreasing the even
dimension by two each time until it is zero. In each step the proof
there makes all places above \(2\) split in the twisting field.
The hypothesis of no rational two-torsion persists at every step.
This uses the local choices in those proofs, beyond the bare
existence of a rank-zero twist.

The final curve has \(E(K)/2E(K)=0\) by Kummer theory. The
Mordell--Weil theorem gives a finite group of odd order, necessarily
trivial by the condition at \(w\). A sufficiently small formal
subgroup of \(E(K_w)\) is isomorphic to an open additive subgroup of
\(K_w\) by the formal logarithm \cite[Chapter IV]{SilAEC}. Its finite
quotient in \(E(K_w)\) has no odd torsion. Indeed an element of odd
prime order in the quotient would lift to one of the same order,
since multiplication by that prime is bijective on the formal
subgroup. Hence the quotient is killed by a power of two. Applying
that power to \(E(K_w)\) places it inside the formal subgroup, where
the intersection of the successive doubles is zero.
\end{proof}

\begin{proof}[Proof of the prescribed-field assertion of Theorem~\ref{iv:A}]
Use Proposition~\ref{iv:sel} and \(T=E[2]\setminus\{O\}\) in
Theorem~\ref{thm:dense} with \(s=g-1\). We refine the
local construction to exclude a \emph{fixed} neighbourhood of the
origin from the image at \(w\). Use a short Weierstrass equation
with coefficients integral at \(w\), obtained by scaling. Write
\(\nu\) for the normalized order at \(w\), \(e=\nu(2)\). In the formal neighbourhood of the origin
a point other than \(O\) has
\[
 \nu(x)=-2h,\qquad \nu(y)=-3h,\qquad h=\nu(-x/y)>0.
\]
All sufficiently large integral \(h\) occur by the local parameter.
Fix such an \(h_0\) and a corresponding affine point \(Q_0\).

For \(s\ge2\), let \(\theta=x(T)\). Use the section \(j\) taking
\(1,\theta,\theta^2\) to \(1,x,x^2\), possible since \(T\) has
degree three. In the direction construction of Theorem~\ref{thm:dense}
write the second variable as \(w'\) and put
\[
 F=2j(R)+w',\qquad G=j(R^2),\qquad f_t=1+tF+t^2G .
\]
Require that all monomial coefficients of \(F\) be integral at \(w\),
its \(x^s\) coefficient a unit and the coefficients of \(G\) of
order at least \(-2e\). These local open conditions are nonempty.
Indeed \(F=x^s\) gives \(R=\theta^s/2\), and reduction of
\(\theta^{2s}\) by the monic integral cubic leaves integral
coefficients. Any nonempty local open set is Zariski dense in
this affine direction space. Avoiding the finitely many proper
algebraic subsets of the proof of Theorem~\ref{thm:dense} still
leaves a local open set containing global directions by weak
approximation. Thus we can retain every additional Zariski open
condition used to prove density.

Fix an odd integer \(B>2e\), independent of \(s\), and prescribe
\(\nu(t)=A_s=2sh_0+B\). This replaces the small-parameter condition at
\(w\) in the Chinese remainder argument. The perturbation
\(tF+t^2G\), including its constant coefficient, has all coefficients
of order at least \(A_s\), with equality on \(x^s\) since
\(2A_s-2e>A_s\). At \(Q_0\) every monomial has order at least
\(-2sh_0\). Hence \(\nu(f_t(Q_0)-1)\ge B>2e\), giving a local lift
by Hensel's lemma. At every point with \(h>h_0+B\), however, the term
in \(x^s\) has strictly smaller order than every other term. Indeed
its order is \(A_s-2sh<0\), and all other monomials in the
perturbation have pole order at most \(2s-1\). Its order is odd,
so no such point lifts. The same holds at \(O\) by the odd order
of the leading coefficient.

For \(s=1\), choose the parameter \(v\) of the pencil with
\(\nu(v)=-b_0\) for a fixed sufficiently large odd \(b_0\). Then
\(4f_v(Q_0)/v^4\) is close enough to one to be a square, uniformly
for all parameters with this valuation, by the explicit polynomial
formula. The slope has order \(-3b_0\), the constant term order
\(-4b_0-2e\). Thus \(O\) has no lift and for \(2h>b_0+2e\)
the linear term dominates with odd order. These conditions preserve
the weak approximation and density argument for the pencil.

In both cases the split fibre at \(T\) gives an \(L\)-point and
degrees two and three give index one. The omitted neighbourhood
\(U\) of \(O\) may be taken to consist of \(O\) and the above points
with \(h>\max(h_0+B,b_0+2e)\). By Proposition~\ref{iv:sel}, the
nested compact sets \(2^j E(K_w)\) intersect in \(O\) alone. Some
\(2^N E(K_w)\) is contained in \(U\), since otherwise their
intersections with the closed complement would have nonempty
intersection. This proves the uniform disjointness.

Suppose a Brauer--Manin point existed on \(C\). Its image on \(E\)
would be orthogonal to \(\operatorname{Br}(E)\) by functoriality.
By \cite[Theorem 7.1]{StollD} it survives descent by the finite
commutative torsor \([2^j]:E\to E\) for every \(j\ge1\). A twist
giving local lifts determines a class in
\(H^1(K,E[2^j])\) with local restrictions the Kummer classes of
the images, up to simultaneous sign. In particular it lies in
\(\operatorname{Sel}_{2^j}(E/K)\). The Kummer exact sequence
\[
 0\longrightarrow E(K)/2^j E(K)\longrightarrow
 \operatorname{Sel}_{2^j}(E/K)\longrightarrow
 \operatorname{Sha}(E/K)[2^j]\longrightarrow0
\]
uses \(\operatorname{Sha}\) for the Tate--Shafarevich group.
For \(j=1\) it gives \(\operatorname{Sha}(E/K)[2]=0\), hence
all the displayed groups vanish for every \(j\). At the finite
place \(w\) taking \(j=N\) already forces the projected point into
\(2^N E(K_w)\), contrary to the disjointness just proved.
\end{proof}

\subsection{Propagation from arbitrary base curves}
The argument with lines of sections admits a variant with two
advantages. The base curve need not have genus one, and the
prescribed odd-degree point can lie in the initial divisor.

\begin{theorem}\label{thm:propbase}
Let \(X/K\) be a smooth projective geometrically integral curve
of genus \(h\ge2\), with local points everywhere, no \(K\)-point
and index one. Let \(T\) be a closed point of odd degree \(d\),
and \(D\) any effective rational divisor of degree \(s\) satisfying
\[
                    2s\ge2h-1+d .
\]
For a Zariski dense set of branch divisors in \(|2D|\) there exist
smooth double covers \(C\to X\) splitting over \(T\) and satisfying
\[
 \begin{gathered}
 g(C)=2h-1+s,\qquad \operatorname{ind}(C)=1,\\
 C(K)=\varnothing,\qquad C(K_v)\ne\varnothing\quad(\text{all }v).
 \end{gathered}
\]
In particular infinitely many geometric isomorphism classes of such
covers exist for every genus
\[
                   G\ge 2h-1+\lceil(3h-1)/2\rceil
\]
if the odd-degree point may be chosen. An empty Brauer--Manin set
on \(X\) implies the same on \(C\).
\end{theorem}
\begin{proof}
Put \(\mathcal L=\mathcal O_X(D)\), \(V=H^0(X,\mathcal L^2)\),
and let \(e\) be the canonical section of \(\mathcal L\)
with divisor \(D\).
Since \(d\ge3\), the degree hypothesis gives \(s\ge h+1\).
Riemann--Roch gives \(\dim V=2s+1-h\) and
\(\dim L(2D-T)=2s+1-h-d\), so restriction to \(T\) is onto.
Choose a basis of \(\mathcal L|_T\) over \(K[T]\) and its
square as basis of \(\mathcal L^2|_T\). As in
Theorem~\ref{thm:dense}, the map
\[
 (R,w)\longmapsto j(R^2)+w,\qquad
 R\in K[T],\quad w\in L(2D-T)
\]
is finite and surjective for any linear splitting \(j\) of restriction.
Take as centre the preimage \((e|_T,e^2-j((e|_T)^2))\) of
\(e^2\), even when \(e|_T=0\).

The dimension of \(L(D)\) is at most \(s\). Indeed, over an
algebraic closure a simple pole at one point alone would give a
degree-one map to the line, impossible for positive genus. Each
additional point in the divisor can increase the dimension by at
most one by taking the leading Laurent coefficient. Therefore
the cone of squares has dimension at most \(s<2s-h=\dim V-1\).
Projection away from the centre again gives a dense open set of
directions whose lines meet its inverse image only at the centre.
For general parameter the image section has reduced zero divisor
disjoint from \(D\) and \(T\). Indeed, at any geometric point
\(P\), subtracting \(P\) and then \(2P\) from \(2D\) gives
dimension drops one and two by Riemann--Roch. The bad sections
with some double zero thus have dimension at most \(\dim V-1\)
by incidence, and vanishing at a prescribed point is a hyperplane.
As before we can impose any further open condition.

Here are the reduction details in this setting. Extend the curve,
line bundle, section and bases of the two spaces of sections over
the integers away from finitely many primes, retaining smooth
geometrically integral fibres. Cohomology and base change after
shrinking the base \cite[Chapter III, Section 12]{Hart} ensures
that these bases specialize to bases and the multiplication
equations specialize with them. In local frames the cover is
defined by squaring a coordinate in \(\mathcal L\). A geometric
square in the function field yields a global square root section,
since in every frame the valuation of a root is half the
nonnegative valuation of the given section. Thus the same
Nullstellensatz identity applied to the multiplication equations
excludes all geometrically split reductions at nonzero parameters
outside finitely many places. The reduced normalization then has
genus at most \(G=2h-1+s\), since at most \(2s\) zeros have odd
multiplicity. Impose \(q+1-2G\sqrt q>4s\). A point away from
the zeros exists by Hasse--Weil and lifts in a local frame.
At parameter zero modulo the prime the section reduces to
\(e^2\), so any point of the reduced base outside its zeros
suffices, again by the same bound. At the excluded finite places
take parameters close to zero, using local points off \(D\).
At real places use the odd-degree lift. These choices leave
infinitely many integral parameters and give density as before.

The value at \(T\) is a nonzero square in the chosen frame
by construction, giving two lifts. The branch degree is \(2s\),
giving the stated genus by
Riemann--Hurwitz. Pullback of a rational divisor of degree one
gives degree two, coprime to the degree \(d\) of a lift of \(T\).
A rational point would map to one on \(X\). Finiteness of both
geometric automorphism groups gives the isomorphism assertion,
and functoriality of Brauer evaluation gives the last assertion
\cite[Lemma 4.8]{CM}.

Finally let \(d_0\) be the least odd integer at least \(h\).
A rational divisor of degree one exists by the index assumption.
Its \(d_0\)-fold multiple is equivalent to an effective rational
divisor by Riemann--Roch. An odd-degree constituent \(T\) exists
and has \(3\le d\le d_0\). The same argument gives effective
\(D\) for every \(s\ge h\). Since
\(\lceil(2h-1+d_0)/2\rceil=\lceil(3h-1)/2\rceil\), the
asserted uniform threshold follows.
\end{proof}
For example, at \(h=13\) the uniform threshold is \(44\).
If one knows a point of odd degree at most seven it drops to
\(41\). These bounds concern covers of the specified base.
A related argument in the companion study of signature
\((2,3,3n)\) \cite[Section 10]{FermatV} uses simple poles and
an odd-degree lift, yielding \(G\ge51\) for its genus-thirteen
base. The linear systems here allow a smaller threshold and
dense variation. The elliptic construction supplies examples
in all possible genera over \(\mathbb Q\).

\section{Classifications with coefficients}\label{sec:lists}
The second construction of Section~\ref{sec:farey} uses a coprimality
identity to remove all primes of a parameter from a primitive sum.
On diagonal curves these primes may instead have several positions
in the sum. We give an exact criterion for retaining them.

\subsection{Prime assignments on diagonal curves}
Let \(\alpha,\beta,\gamma\) be pairwise coprime nonzero signed integers.
For \(n,m\ge2\), write \(\delta=\gcd(n,m)\) and \(L=\operatorname{lcm}(n,m)\).
Consider the smooth projective model of
\begin{equation}\label{eq:obsdiag}
                       \alpha x^n+\beta y^m=\gamma .
\end{equation}
We call an affine point with \(xy\ne0\) interior. Write
\(t=\alpha x^n/\gamma=U_0/U_\infty\) in lowest terms, \(U_\infty>0\),
and put \(U_1=U_\infty-U_0\). The three integers are pairwise coprime.
In \(G=\mathbb Z/n\oplus\mathbb Z/m\) set
\[
 c_0=(1,0),\qquad c_1=(0,1),\qquad c_\infty=(-1,-1),\qquad
 D_q=(v_q(\gamma/\alpha),v_q(\gamma/\beta)).
\]
The respective orders of the columns are \(e_0=n,e_1=m,e_\infty=L\).
For each \(q\) with \(D_q\ne0\) choose an index \(j\) and
\(1\le k_q<e_j\) such that \(D_q+k_qc_j=0\). A complete choice is an
assignment. If some such prime has no choice, no assignment exists.
Set \(K_j=\prod q^{k_q}\), over primes assigned to \(j\), the empty
product being one.

\begin{lemma}\label{lem:assign}
The interior parameters are given exactly by assignments and triples
\begin{equation}\label{eq:obsprimitive}
 U_0+U_1=U_\infty,\qquad |U_j|=K_j z_j^{e_j},\qquad z_j\in\mathbb Z_{>0},
\end{equation}
with pairwise coprime terms and \(U_\infty>0\), subject to
\((\gamma/\alpha)t>0\) if \(n\) is even and
\((\gamma/\beta)(1-t)>0\) if \(m\) is even.
If the three terms have a signature as in Lemma~\ref{lem:fixed},
or if their signature is hyperbolic and \(\mathrm{FC}\) holds, then
\(z_j=1\) at every position with \(e_j\ge10\).
\end{lemma}
\begin{proof}
The required powers are \(x^n=(\gamma/\alpha)t\) and
\(y^m=(\gamma/\beta)(1-t)\). A prime divides at most one \(U_j\).
Because \(1-t=U_1/U_\infty\), the pair of valuations of
\(t,1-t\) is given by
\[
\begin{array}{c|ccc}
 &q\mid U_0&q\mid U_1&q\mid U_\infty\\ \hline
 v_q(t)&v_q(U_0)&0&-v_q(U_\infty)\\
 v_q(1-t)&0&v_q(U_1)&-v_q(U_\infty).
\end{array}
\]
Adding \(D_q\) and reducing the first coordinate modulo \(n\),
the second modulo \(m\), the two power conditions read
\(D_q+v_q(U_j)c_j=0\). If the prime divides no term we need \(D_q=0\).
For zero \(D_q\) all positive valuations must be multiples of the
appropriate orders. Otherwise \(v_q(U_j)\equiv k_q\bmod e_j\) for
the unique allowed residue at that position. These conditions give
precisely the indicated factorizations. Conversely the factorizations
supply both valuation conditions at every prime. Together with the signs
they give rational roots by unique factorization. Under either table
criterion, permute the signed terms \(U_0,U_1,-U_\infty\) and change
all signs if needed. Their absolute values occur in Table~\ref{tab:ten}.
A prime of \(z_j\) would contribute valuation at least \(e_j\), whereas
the table has maximum nine.
\end{proof}

For the next criterion let \(h(u)\) be the gcd of the positive prime
valuations of a nonzero integer \(u\), with \(h(\pm1)=0\). Write
\(R_e(u)=\prod_{q\mid u}q^{v_q(u)\bmod e}\) using least nonnegative
residues. For each position \(j\) put
\(r_j=\gcd(e_j,h(K_j))\), so the absolute value there is an
\(r_j\)-th power. A value of one imposes no restriction. In particular, if every
assignment satisfies \(\min_j r_j\ge3\), then under
\(\mathrm B\) there is no interior point. Indeed, the three
nonzero absolute values are powers of these exponents, even when
a base equals one. Moving one term in the signed sum and, if
necessary, reversing all signs gives a forbidden primitive sum.
The case of no assignments is already excluded by
Lemma~\ref{lem:assign}.

\begin{theorem}\label{thm:obsdiag}
Suppose every positive prime valuation \(k\) of each coefficient
satisfies its respective condition
\[
\begin{array}{c|l}
\alpha & n\mid k\ \text{or}\ \delta\nmid k\\
\beta & m\mid k\ \text{or}\ \delta\nmid k\\
\gamma & L\mid k\ \text{or}\ (n\nmid k\ \text{and}\ m\nmid k).
\end{array}
\]
With \(t=\alpha x^n/\gamma\) the assignment is unique, and
\[
\begin{split}
 (e_0,e_1,e_\infty)&=(n,m,L),\\
 (K_0,K_1,K_\infty)&=(R_n(\alpha),R_m(\beta),R_L(\gamma)),\\
 (r_0,r_1,r_\infty)&=(\gcd(n,h(\alpha)),\gcd(m,h(\beta)),
                              \gcd(L,h(\gamma))).
\end{split}
\]
If all positive coefficient valuations are less than \(\delta\),
\(\delta\ge10\), and either a fixed signature from Lemma~\ref{lem:fixed}
divides the \(r_j\) after a permutation or
\(\sum_j1/r_j<1\) and \(\mathrm{FC}\) holds, the complete list of
interior rational points consists
of the pairs \((\pm1,\pm1)\) satisfying \eqref{eq:obsdiag}.
The genus is \(1+(nm-n-m-\delta)/2\). The boundary is given by
\(x=0,\ y^m=\gamma/\beta\), by \(y=0,\ x^n=\gamma/\alpha\),
and at infinity by the roots of \(u^\delta=-\alpha/\beta\).
\end{theorem}

\begin{proof}
The two radicals giving \(x,y\) over the \(t\)-line have degree
\(nm\) together over \(\overline{\mathbb Q}\). Indeed, the first
has degree \(n\) by its simple zero at zero. It is unramified at
one, where the second has a simple zero even after this extension,
so the latter still has degree \(m\). The automorphisms multiplying
each radical by a root of unity form the entire geometric group.
The two columns at zero and one are the coordinate generators
of \(\mathbb Z/n\oplus\mathbb Z/m\) and the constants are
\(\gamma/\alpha,\gamma/\beta\).
A prime of \(\alpha\) gives \(D_q=(-k,0)\).
If nonzero it can go to zero with residue \(k\bmod n\), never
to one, and to infinity only if
\(z\equiv-k\bmod n,\ z\equiv0\bmod m\) is soluble. By the
Chinese remainder theorem this last possibility is equivalent
to \(\delta\mid k\). The argument for \(\beta\) exchanges the axes.
A prime of \(\gamma\) gives \((k,k)\), vanishing exactly for
\(L\mid k\). Otherwise it goes to infinity with residue \(k\bmod L\)
and could go to an axis only if one of \(m,n\) divided \(k\).
This proves uniqueness and the expressions for the \(K_j\).
The orders follow from \(\gcd(e,k\bmod e)=\gcd(e,k)\), including
valuations that have become zero.

Under the additional bounds on valuations the three \(K_j\) are
\(|\alpha|,|\beta|,|\gamma|\). Lemma~\ref{lem:assign} forces
all \(z_j=1\), hence \(|x|=|y|=1\). Riemann--Hurwitz yields
the genus, since at zero, one
and infinity the indices are respectively \(n,m,L\). For the last,
over the geometric completed base field a unit has roots of all orders,
and adjoining the two radicals amounts to adjoining roots of
\(1/t\) of orders \(m,n\), giving index \(L\). Thus
\(2g-2=nm(1-1/n-1/m-1/L)\). At infinity the function
\(u=y^{m/\delta}/x^{n/\delta}\) is regular and nonzero, with
\(u^\delta\) tending to \(-\alpha/\beta\). Its deck character
has order \(\delta\) and is trivial on the diagonal inertia,
so it separates the \(\delta\) geometric points over infinity.
Explicitly, a pair \((\xi,\eta)\in\mu_n\times\mu_m\) multiplies
\(u\) by \(\eta^{m/\delta}\xi^{-n/\delta}\), ranging over
all \(\delta\)-th roots of unity. Thus the \(\delta\) distinct
values label the points equivariantly under Galois, giving precisely
the rational roots. On either affine axis the other coordinate is
nonzero, so one partial derivative is nonzero. The affine equations
then describe the normalized fibres without further branches.
\end{proof}

For the ten numerical applications one can impose divisibility
conditions separately on each exponent.
\begin{corollary}\label{cor:obsall}
For each row \((A,B,C;i,j,k)\) of Table~\ref{tab:ten}, let \(n,m\)
be even positive integers with \(\gcd(n,m)\ge10\),
\(i\mid n,\ j\mid m,\ k\mid\operatorname{lcm}(n,m)\).
Then the smooth projective curve
\[
                        A x^n+B y^m=C
\]
has precisely the four rational points \((\pm1,\pm1)\).
In particular, taking \(2520\mid n,m\) works simultaneously
for all ten rows.
\end{corollary}
\begin{proof}
All positive valuations are at most nine. The effective orders
in Theorem~\ref{thm:obsdiag} are multiples of \(i,j,k\), respectively,
since the coefficients are the displayed powers. The fixed case
of Lemma~\ref{lem:fixed} applies. Neither \(C/A\) nor \(C/B\) is
the required power since a prime of \(C\) has valuation between
one and nine in either fraction. A negative number has no even
root at infinity. Both exponents are even, giving all four signs.
The lcm of the exponents in the table is \(2520\).
\end{proof}

In row 4 one can take \(n=m=42\).
The three twist columns in \(G\) are \((-7,0),(0,-3),(2,2)\).
Quotienting by the first two leaves \(\mathbb Z/7\oplus\mathbb Z/3\),
generated by the last column. Removing all three twists by a quotient
therefore leaves nothing, whereas the assignment retains
\((7,3,2)\).

\subsection{Hyperelliptic families and the limits of the tests}
An exponent two leaves its radical unrestricted by the cutoff of ten.
It is enough to control the other two entries to force the abscissa.

\begin{corollary}\label{cor:obshyp}
Let \(n\ge10\) be even and \(\alpha,\beta\) nonzero coprime
signed integers with all positive valuations odd and less than
\(n\). Suppose
\[
         \frac1{\gcd(n,h(\alpha))}
           +\frac1{\gcd(n,h(\beta))}<\frac12 .
\]
Assume \(\mathrm{FC}\), or suppose the three effective orders
\(\gcd(n,h(\beta)),2,\gcd(n,h(\alpha))\)
are multiples, after permutation, of one of the signatures in
Lemma~\ref{lem:fixed}. The rational points with \(XY\ne0\)
on \(Y^2=\alpha+\beta X^n\) are exactly
\[
              X=\pm1,\qquad Y^2=\alpha+\beta,\qquad Y\ne0.
\]
The remaining affine points have \(X=0,\ Y^2=\alpha\) or
\(Y=0,\ X^n=-\alpha/\beta\). The points at infinity correspond
to square roots of \(\beta\).
\end{corollary}

\begin{proof}
Use \eqref{eq:obsdiag} with coefficient triple
\((-\beta,1,\alpha)\), \(m=2,\delta=2,L=n\).
The positive valuations are odd and below \(n\), giving the
unique choice at each prime in Theorem~\ref{thm:obsdiag}.
The effective orders are \(\gcd(n,h(\beta)),2,\gcd(n,h(\alpha))\).
Lemma~\ref{lem:assign} applied just at zero and infinity
forces \(|U_0|=|\beta|,\ U_\infty=|\alpha|\), hence
\(|X|=1\). The other assertions follow by substitution and
the leading coefficient at infinity.
\end{proof}

The general criterion has a useful application in which the
additional hypothesis can always be removed.
\begin{corollary}\label{cor:twelve}
The following pairs and their reversals give twelve models in six
reciprocal pairs with complete unconditional lists as in
Corollary~\ref{cor:obshyp}.
Take even \(n\ge10\) divisible by the indicated number \(b\).
The column \(u\) gives the positive ordinate at both \(X=\pm1\).
Each model has exactly four rational points, except for the first
row and its reversal, which have two further points over zero and
infinity, respectively.
\[
\begin{array}{r|r|r|r}
  \alpha&\beta&b&u\\ \hline
  1&2^3&3&3\\
  -7^3&2^9&9&13\\
  2^7&17^3&21&71\\
  17^7&76271^3&21&21063928\\
  -1414^3&65^7&21&2213459\\
  -9262^3&113^7&21&15312283
\end{array}
\]
\end{corollary}
\begin{proof}
For the first row the smallest allowed \(n\) is twelve. The
sum in the corollary is at most \(1/12+1/3\) there, equals
\(1/3+1/9\) in the second row and \(1/7+1/3\) elsewhere.
All nonunit coefficient bases are squarefree. The second row
uses signature \((2,3,9)\) and the last four use \((2,3,7)\).
For the first row, which need not satisfy the fixed-signature
hypothesis, we argue directly. Write \(Z=2 X^{n/3}\). Then \(Y^2=1+Z^3\).
Since \(n/3\) is even, the only possible finite abscissas are
\(0,2\), as we verify next. They give \(X=0\) and \(X=\pm1\).

Here we use \(x,y\) as elliptic coordinates, \(W\) for a shifted coordinate and \(\eta\) for the descent maps. The curve \(y^2=x^3+1\)
has finite rational abscissas \(-1,0,2\) only. For clarity,
translate \(x\) by writing \(W=x+1\). The equation becomes
\(y^2=W^3-3W^2+3W\), with isogenous curve
\(y^2=W^3+6W^2-3W\).
In the standard two-isogeny descent formula
\(2^{\operatorname{rank}+2}=|\eta(E)|\,|\eta(E')|\)
\cite[Chapter III]{ST}, the maps take the square class of the abscissa, the
linear coefficient at \((0,0)\), and one at infinity.
Only the classes \(\pm1,\pm3\) occur as candidates. At any
prime other than three, a positive valuation of the abscissa equals
the valuation of the right hand side, since the linear coefficient
is a unit. A negative valuation is multiplied by three because the
cubic term then dominates. Both arguments force even valuation.
The first image consists of positive classes because \(W^2-3W+3>0\). On the second, class \(-1\)
would imply \(L^2=-M^4+6M^2H^2+3H^4\) for coprime integers
\(M,H\), by setting \(W=-M^2/H^2\). Modulo three it forces
\(3\mid M\), giving valuation one on the right. The second image
contains \(-3\), so it also omits \(3\). Both images therefore have size two and the rank is zero.
Reduction at \(5\) and \(11\) bounds the torsion by six, since the
two orders are six and twelve, and prime-to-residue-characteristic
torsion injects. The points \(O,(-1,0),(0,\pm1),(2,\pm3)\)
give the full list in the original coordinates. 

The reciprocal change \((X,Y)\mapsto(1/X,Y/X^{n/2})\) extends
to an isomorphism of the smooth projective models and exchanges
the fibres over zero and infinity. Only the first row and its
reversal have any further rational points, the two over zero
or infinity corresponding to the unit coefficient. Indeed a nonunit
coefficient has an odd prime valuation and the ratio required for
\(Y=0\) has a nonzero valuation of absolute value less than \(n\).
\end{proof}

These lists pull back to binary forms. Let \(F,G_1\) be
homogeneous forms of the same degree \(d\ge1\) over \(\mathbb Q\)
without a common geometric zero on \(\mathbb P^1\). If
\(\alpha G_1^n+\beta F^n\) is squarefree, the double cover
defined by \(V^2=\alpha G_1^n+\beta F^n\), with \(V\) of
weight \(nd/2\), has genus \(nd/2-1\) by Riemann--Hurwitz.
Its rational points are found by factoring \(F-XG_1\) for each
finite listed \(X\) and taking \(V=YG_1^{n/2}\) there. At a zero
of \(G_1\), use \(V/F^{n/2}=\pm\sqrt\beta\). Indeed the morphism
to the initial curve is given on the first chart by
\((F/G_1,V/G_1^{n/2})\) and on the second by the reciprocal
chart. This includes rational zeros at infinity of the binary
forms.

Finally, two obstructions distinguish general twists from signed
ones. In \(2x^5+511y^3=1\), the prime two can be assigned to
zero with residue one or to infinity with residue nine modulo
fifteen. The point \((1/4,1/8)\) gives \(t=1/512\) and realizes
the latter choice. Ignoring a possible denominator assignment can
therefore miss actual points. More fundamentally, for every
\(N\ge4\) the hyperbolic curve
\[
                         2x^N+3y^N=5
\]
has the interior point \((1,1)\). Its primitive triple \((2,3,5)\)
has no nontrivial power in any position. The columns at two and
three generate \(G\), and the unique assignment gives
\((r_0,r_1,r_\infty)=(1,1,1)\). More generally any positive
primitive sum \(A+B=C\) can be realized at \((1,1)\) in
\(Ax^N+By^N=C\), with \(N\) arbitrarily large.
Thus geometric hyperbolicity alone cannot force all interior
parameters of arbitrary twists into the Fermat--Catalan list.
The residual problems in \eqref{eq:obsprimitive} are equations
with coefficients, and their classification requires further
arithmetic input.

\subsection{A common finite list from rational heights}\label{iv:abc}
The single-pattern test above may fail for a particular twist.
One can instead keep all assignments and pay for the bad primes in a
height bound. We give this argument separately because its hypothesis
differs from every fixed-signature input.

For a nonzero integer \(c\) let \(\operatorname{rad}(c)\) denote the
product of its distinct prime factors. We require only the following
single instance of the effective \(abc\) estimate proposed in
\cite[Main Theorem]{ABC}. For positive pairwise coprime \(a,b,c\) with
\(a+b=c\), assume a known constant \(C_*\ge1\) such that
\begin{equation}\label{iv:abchyp}
 c\le\max\{C_*,\operatorname{rad}(abc)^{12/11}\}.
\end{equation}
Only effectivity of the constant is used below.
We treat \eqref{iv:abchyp} as a hypothesis.

\begin{proposition}\label{iv:abcprop}
Let \(A,B,C\in\mathbb Q^\times\), and let \(S\) contain all primes
where \(C/A\) or \(C/B\) has nonzero valuation. Put
\(R_S=\prod_{q\in S}q\). Under \eqref{iv:abchyp} all interior
rational points on all the curves
\[
 Ax^n+By^m=C,\qquad n,m\ge2,\qquad
 \rho=\frac1n+\frac1m+\frac1{\operatorname{lcm}(n,m)}<1
\]
have parameter \(t=Ax^n/C\) in a single finite set depending only on
\(R_S,C_*\). More precisely, write
\(t=U_0/U_\infty\) in lowest terms with \(U_\infty>0\), and put
\(U_1=U_\infty-U_0\). Then
\[
 M=\max_j |U_j|\le H_S:=\max(C_*,R_S^{12}).
\]
\end{proposition}
\begin{proof}
The valuation argument of Lemma~\ref{lem:assign} off \(S\)
requires only that \(C/A,C/B\) are units there. In detail, a prime
outside \(S\) dividing \(U_0\) has order divisible by \(n\)
because \(x^n=(C/A)t\). One dividing \(U_1\) has order divisible
by \(m\) because \(y^m=(C/B)(1-t)\). A prime dividing
\(U_\infty\) occurs in both denominators without cancellation and
has order divisible by \(L=\operatorname{lcm}(n,m)\).
Consequently
\[
 \operatorname{rad}(U_0U_1U_\infty)
 \le R_S |U_0|^{1/n}|U_1|^{1/m}|U_\infty|^{1/L}
 \le R_S M^\rho .
\]
The inequality \(\rho<1\) actually gives \(\rho\le5/6\).
To see this, order \(m\le n\). For \(m\ge3\) the pair \((3,3)\)
is excluded and \(\rho\le1/3+2/4=5/6\).
For \(m=2\) one has \(\rho=1/2+2/n\) for even \(n\), which must
be at least six, and \(\rho=1/2+3/(2n)\) for odd \(n\), which
must be at least five.

Moving the unique term of opposite sign in the signed sum
\(U_0+U_1-U_\infty=0\) to the other side and taking absolute
values yields a primitive positive sum with largest term \(M\).
If \(M>C_*\), inequality \eqref{iv:abchyp} gives
\[
   M\le (R_S M^{5/6})^{12/11}
   =R_S^{12/11}M^{10/11},
   \qquad M\le R_S^{12}.
\]
Thus enumerating the coprime pairs \(U_0,U_\infty\) in the stated
box and discarding \(U_1=0\) gives the asserted finite set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{iv:D}]
Use the coefficient triple \((-\beta,1,\alpha)\) and \(m=2\).
Take \(S\) to be the support of \(\alpha\beta\) together with
any primes at which either factor has nonzero valuation, so that
cancellations do not lose a bad prime. For \(n\ge5\), the polynomial
\(\alpha+\beta X^n\) has only simple zeros since its derivative
can vanish only at zero. The double cover has \(n\) finite branch
points and one further branch point precisely for odd \(n\).
Thus
\[
 g(H_n)=\lfloor(n-1)/2\rfloor,\qquad
 1/n+1/2+1/\operatorname{lcm}(2,n)<1.
\]
For \(z\in\mathbb Q\) let \(H(z)\) be the maximum of the absolute
numerator and positive denominator in lowest terms. Multiplication
can only cancel common factors, so \(H(zw)\le H(z)H(w)\).
Also \(H(z^n)=H(z)^n\). If \(XY\ne0\), then
\[
 H(X)^n=H(-\alpha t/\beta)\le H(\alpha/\beta)H_S
\]
by Proposition~\ref{iv:abcprop}. The same bound holds at \(Y=0\)
since \(X^n=-\alpha/\beta\). When \(X\ne0,\pm1\), one has
\(H(X)\ge2\). It therefore suffices to take the least nonnegative
integer \(N_{\alpha,\beta}\) with
\(2^{N_{\alpha,\beta}}\ge H(\alpha/\beta)H_S\).
For each remaining index, test the rational \(n\)-th roots of
\(-\alpha t/\beta\) at the bounded parameters and test the resulting
ordinates by squareness. The missing finite cases have \(Y=0\) or
\(X=0,\pm1\) and are checked in the original equation.
At infinity use \(s=1/X\). For \(n\) even,
\((Y s^{n/2})^2=\beta+\alpha s^n\) gives the roots of \(\beta\).
For \(n\) odd, \((Y s^{(n+1)/2})^2=s(\beta+\alpha s^n)\)
has a unique smooth rational point at \(s=0\).
These rules are uniform in the parity of all larger indices.
\end{proof}
The same height calculation gives a statement uniform in both exponents.
\begin{corollary}\label{cor:allpairs}
Assume \eqref{iv:abchyp} and fix \(A,B,C\in\mathbb Q^\times\).
For \(n,m\ge2\) with \(1/n+1/m+1/\operatorname{lcm}(n,m)<1\),
all solutions of \(Ax^n+By^m=C\) in rational numbers
\(x,y\notin\{0,1,-1\}\), including both indices, form a single
effectively computable finite list. All affine solutions with
an exceptional coordinate can also be described by finitely many
points and parity rules for the free exponents.
\end{corollary}
\begin{proof}
At an interior parameter in Proposition~\ref{iv:abcprop},
both \(H(t)\) and \(H(1-t)\) are at most \(H_S\). Therefore
\[
 2^n\le H(C/A)H_S,\qquad 2^m\le H(C/B)H_S
\]
when both coordinates are nonexceptional. Test each resulting
exponent pair and parameter by rational root extraction. For
\(x=0,1,-1\), fix the parity of \(n\) and put
\(w=(C-Ax^n)/B\). When \(w\notin\{0,1,-1\}\), the inequality
\(2^m\le H(w)\) again gives a finite test. Otherwise the only
possible \(y\) are \(0,1,-1\), determined by signs and parity.
For exceptional \(y\) exchange the two summands. In each list
retain only the stipulated exponent pairs.
\end{proof}
Thus for a fixed rational gap \(K\ne0\) the hyperbolic pairs
in \(y^m-x^n=K\) require no denominator restriction under
\eqref{iv:abchyp}. Outside that range, ordering the exponents
leaves just \((2,2),(2,3),(2,4),(3,3)\).
For instance \(m=n=2\) gives infinitely many nonexceptional
solutions by taking \(y-x=u,\ y+x=K/u\) for varying
\(u\in\mathbb Q^\times\).

The tower bound in this argument certifies termination but makes
direct enumeration impractical. For the twelve families in Corollary~\ref{cor:twelve}
the explicit lists are unconditional and avoid this bound entirely.

\section{Cubic factors with auxiliary functions}\label{sec:ppcubes}
We now use \(\mathrm C_3\) in place of a classification of
power triples. The auxiliary function may have arbitrary degree.
Its local behaviour, however, is important. All covers in this
section are normalized component by component if necessary.

\begin{lemma}\label{lem:unit}
For \(m\ge2\), a nonzero rational function \(f\) on a smooth curve over \(\mathbb Q\) and a
rational base point \(P\), write \(f=t^\nu u(t)\) at a rational
local parameter \(t\), with \(u(0)\ne0\). The rational points
over \(P\) on \(y^m=f\) correspond bijectively to
\[
 z^{e}=u(0),\qquad z\in\mathbb Q,\qquad e=\gcd(m,\nu).
\]
\end{lemma}
\begin{proof}
Indeed \(y^{m/e}t^{-\nu/e}\) is an \(e\)-th root of the unit.
Its possible residues give an unramified algebra by simple-root lifting.
Above each residue the remaining equation is totally ramified of degree
\(m/e\), forced by the denominator of \(\nu/m\) in lowest terms.
Thus there is one point with precisely that residue field. A change
of parameter scales the unit residue by an \(e\)-th power.

\end{proof}

At a prime of the sum of cubes, we require the auxiliary factor
to contribute no valuation. This permits exponents of either sign
on the two distinguished factors.
\begin{theorem}\label{thm:ppcubic}
Let \(m\ge2,\ \alpha,\beta\in\mathbb Z,\ D\in\mathbb Q^\times\),
and \(R\in\mathbb Q(X)^\times\). Assume that at each prime \(q\)
and each \(q\)-adic unit \(x\) with \(x^3+1\equiv0\bmod q\),
\(R(x)\) is a unit. Examples for arbitrary \(S,T\in\mathbb Z[X]\)
and \(\gamma\in\mathbb Z\) are
\[
 R(X)=X^\gamma\frac{1+(X^3+1)S(X)}{1+(X^3+1)T(X)}.
\]
Define \(k_q=v_q(D)\bmod m\). Assume the following exclusions in
\(\mathbb Z/m\mathbb Z\),
\begin{align*}
 k_q&\notin\{\alpha,2\alpha\} &&(q\ne3),\\
 k_3&\ne \alpha+\beta,\\
 k_q&\notin\{j\beta:1\le j\le5\} &&(q\equiv1\bmod3).
\end{align*}
Under \(\mathrm C_3\), all rational points of
\[
             D y^m=(X+1)^\alpha(X^2-X+1)^\beta R(X)
\]
lie over \(0,-1,\infty\) and the rational zeros and poles of
\(R\). Applying Lemma~\ref{lem:unit} at these values gives the entire list.
\end{theorem}
\begin{proof}
Suppose \(X=a/b\) in lowest terms avoids that list of base
values. Put \(U=a+b,\ V=a^2-ab+b^2\). Every prime of
\(UV\) is prime to \(ab\), and the hypothesis on \(R\) gives
\[
          \alpha v_q(U)+\beta v_q(V)\equiv k_q\bmod m
           \qquad(q\mid UV).
\]
Since \(V=U^2-3ab\), a common prime of \(U,V\) must be three.
At \(3\mid U\) we have \(v_3(V)=1\), and the second exclusion
forces \(v_3(U)\ge2\). If \(3\nmid U\), then \(3\nmid V\).
Away from three, every positive valuation of \(U\) is at least
three. At a prime \(q\ne3\) dividing \(V\) the residue of
\(-a/b\) has exact order three, giving \(q\equiv1\bmod3\).
Every such valuation of \(V\) is at least six. Thus \(UV\)
meets the hypothesis of the two-cubes input but its quadratic
factor cannot supply the asserted prime.
\end{proof}

\subsection{Exceptional primes of an arbitrary auxiliary factor}
There is a finite sufficient test when the unit condition fails.
Write \(L=X+1\) and \(Q=X^2-X+1\). By removing factors of \(L,Q\)
from an auxiliary function and changing \(\alpha,\beta\), we can
write the right hand side as \(L^\alpha Q^\beta A/B\), where
\(A,B\in\mathbb Z[X]\setminus\{0\}\) have no common polynomial
factor and \(\gcd(AB,LQ)=1\) in \(\mathbb Q[X]\). Define
\[
 E=\{3\}\cup\{q:v_q(D)\ne0\}\cup
      \{q:q\mid \operatorname{Res}(AB,LQ)\}.
\]
The resultant is a nonzero integer by the coprimality assumption.

\begin{proposition}\label{iv:local}
Assume \(\mathrm C_3\) and suppose none of
\(\alpha,2\alpha,\beta,2\beta,3\beta,4\beta,5\beta\)
is zero modulo \(m\). For \(q\in E\) use the following tests
on units \(x\) in \(\mathbb Z_q\).
\[
\begin{array}{c|l}
 q=3 & v_3(L(x))=1\\
 q\ne3 & v_q(L(x))\in\{1,2\}
          \quad\text{or}\quad v_q(Q(x))\in\{1,2,3,4,5\}.
\end{array}
\]
Suppose that at each such \(q\), no unit passing the indicated
test with \(A(x)B(x)\ne0\) makes
\[
   \frac{L(x)^\alpha Q(x)^\beta A(x)}{D B(x)}
                     \quad\text{an }m\text{-th power in }\mathbb Q_q^\times.
\]
Then the conclusion of Theorem~\ref{thm:ppcubic} holds for
\(R=A/B\). Each exclusion admits a finite check.
\end{proposition}
\begin{proof}
Outside \(E\), a zero of \(LQ\) modulo \(q\) cannot be a zero of
\(AB\) because the resultant is a unit. The congruences used in
Theorem~\ref{thm:ppcubic} therefore exclude the indicated valuations
outside \(E\). At primes in \(E\) the local tests exclude them
directly. Thus every positive valuation of \(a^3+b^3\) is at least
three, and every prime other than three in the quadratic factor
has valuation at least six. The contradiction with \(\mathrm C_3\)
and the fibre calculation are unchanged.

For the finite check, first partition units modulo \(q^6\).
On each retained ball, the valuations of \(L\) and \(Q\) are
constant. At three this uses \(v_3(Q)=1\) when \(3\mid L\).
For a nonzero \(w\in\mathbb Q_q\), membership in the group of
\(m\)-th powers depends only on the residue of \(v_q(w)\) modulo
\(m\) and the residue of \(q^{-v_q(w)}w\) modulo \(q^j\), where
\(j=2v_q(m)+1\). Indeed, a unit root modulo \(q^j\) lifts by
Hensel's lemma, and reduction proves necessity.

Here are details of a terminating subdivision that also handles
zeros of \(AB\). Factor \(AB\) into distinct irreducible integral
polynomials with their multiplicities over \(\mathbb Q\), recording
the sign of each multiplicity in \(A/B\). For a ball
\(x=c+q^k z,\ z\in\mathbb Z_q\), expand each factor and \(L,Q\)
as polynomials in \(z\). If every nonconstant coefficient has
valuation at least \(j\) above the constant term in each polynomial,
the test is constant throughout that ball. If this holds for all
but a single factor \(P\) of \(AB\), test whether the coefficient
of \(z\) in \(P(c+q^k z)\) has valuation \(h\) at most that of the
constant term and strictly below all higher coefficients.
In that event \(q^{-h}P(c+q^kz)\) maps \(\mathbb Z_q\) bijectively
onto \(\mathbb Z_q\). Its reduction is affine with invertible slope,
and each target has a unique lift by Hensel's lemma. Away from its
zero the possible values of \(P\) are exactly
\(q^{h+i}u,\ i\ge0,\ u\in\mathbb Z_q^\times\).
It suffices to try \(0\le i<m\) and units modulo \(q^j\), using
the signed multiplicity in \(A/B\).

Subdivide any undecided ball into its \(q\) children. Along a nested
infinite path the centres converge to a unit \(x_0\). For each
polynomial nonzero at \(x_0\) the constant term stabilizes in
valuation while all other coefficients tend to zero. If a factor
vanishes at \(x_0\), it is unique and simple by coprimality and
separability. Its linear coefficient has valuation
\(k+v_q(P'(x_0))\) for large \(k\), and the higher ones have
valuation at least \(2k\). Its constant term has valuation at
least that of the linear term by evaluation at the root in the
ball. One of the two tests must therefore terminate the path.
An infinite finitely branching tree would have an infinite path
by successive choice of a child with infinitely many descendants.
This proves termination.
\end{proof}

For example take \(y^6=2(X^3+1)\). Now \(E=\{2,3\}\).
At two the forbidden contacts with \(L\) give valuation two or
three on the right and \(Q\) is a unit. At three the forbidden
contact gives valuation two. The only possible bases are
\(0,-1,\infty\). The value two at zero has no sixth root, the
simple zero at \(-1\) contributes one point and the pole at
infinity would require a cube root of two by Lemma~\ref{lem:unit}.
Thus the point \((-1,0)\) is the entire list under \(\mathrm C_3\).
The unit hypothesis of Theorem~\ref{thm:ppcubic} fails at two.

\subsection{Examples and pullbacks}
\paragraph{Hyperelliptic curves.}
Take \((\alpha,\beta)=(-2,1)\), \(D=R=1\).
All exclusions hold for \(m\ge6\). The change
\(t=(X-1)/(X+1)\) identifies the cover with
\[
                    1+3t^2=4y^m .
\]
By Theorem~\ref{thm:ppcubic} the affine rational points are precisely \(t=\pm1,\ y^m=1\).
The omitted value \(X=-1\) corresponds to infinity, where there
is one rational point for odd \(m\) and none for even \(m\),
since the leading coefficient \(4/3\) in the equation for \(t^2\)
is nonsquare. The double cover of the \(y\)-line has \(m\) simple finite branch
points and one further branch point exactly for odd \(m\). Its genus
is \(\lfloor(m-1)/2\rfloor\).
At \(m=5\) the third exclusion fails, and at \(m=4\) the first one fails.

These lists extend to arbitrary maps of the line. For relatively
prime binary forms \(F,G\) of the same degree \(d\ge1\), put
\(\epsilon=m\bmod 2\). Assume the binary form on the right of
\[
        W^2=G^\epsilon(4F^m-G^m)/3
\]
is squarefree. It has degree \(d(m+\epsilon)\), so the genus is
\(d(m+\epsilon)/2-1\). On \(G\ne0\), take
\(y=F/G\) and \(t=W/G^{(m+\epsilon)/2}\).
Thus every rational base point in this chart is a root of
\(F-G\), or of \(F+G\) when \(m\) is even. Conversely every
such root gives both values \(W=\pm G^{(m+\epsilon)/2}\).
At a rational root of \(G\), odd \(m\) gives one simple branch point
and even \(m\) requires a square root of \(4/3\), since \(F\ne0\).
This describes every normalized fibre, including the base at infinity.

\paragraph{Fixed radical degree, growing genus.}
For every \(m\ge6\) and \(h\ge1\) the curve
\[
                   y^m=(X^3+1)(1+(X^3+1)^h)
\]
has precisely \(2+\mathbf 1_{\{m\ {\rm even},\ h\ {\rm odd}\}}\)
rational points under the same assumption. In fact
\(\alpha=\beta=D=1\) and \(R=1+(X^3+1)^h\) work.
The auxiliary factor has no rational root, since the only
possible equation is \(X^3=-2\). At zero the value is two,
at \(-1\) there is a simple zero, and at infinity Lemma~\ref{lem:unit} gives
the rational roots of unity of order dividing \(\gcd(m,3(h+1))\).
All zeros are simple since the auxiliary derivative is
\(3h X^2(X^3+1)^{h-1}\). Thus the curve is geometrically
integral by total ramification at \(-1\). With \(N=3(h+1)\),
Riemann--Hurwitz gives
\[
              2g=(m-1)(N-1)-\bigl(\gcd(m,N)-1\bigr).
\]
Both examples are independent of the strong Fermat--Catalan table.
\section{Effective determination for a fixed gap}\label{sec:ppgap}
We now fix \(K\in\mathbb Q^\times\) and consider
\(y^m=x^n+K\). The goal is a single list for many indices.
The proof uses an effective two-variable unit equation after
enlarging the set of places to include the primes of the gap.

\subsection{One bounded exponent}
The following observation isolates the classical part of the argument.
In particular it allows arbitrary powers of the primes in \(S\)
in the denominators.

\begin{proposition}\label{iv:beg}
Fix \(m\ge2\) and a finite set \(S\) of primes. Then
\[
 y^m=x^n+K,\quad x,y\in\mathbb Z_S,\quad
 x\notin\{0,1,-1\},\quad n\ge2,\quad(m,n)\ne(2,2)
\]
has a finite effective list of triples \((x,y,n)\). One may instead
fix \(n\) and require \(y\notin\{0,1,-1\}\).
\end{proposition}
\begin{proof}
Enlarge \(S\) by the primes in the denominator of \(K\) and
include the real place in the convention for places in \cite{BEG}.
Write \(f(T)=T^m-K\) and apply the results there to
\(f(y)=x^n\) with coefficient one over \(\mathbb Q\).
This polynomial is separable because \(f'(T)=mT^{m-1}\) and
\(f(0)\ne0\). The right hand base is nonzero and is not a root
of unity. Thus \cite[Theorem 2.3]{BEG} gives a computable upper
bound on \(n\). For each \(n\ge3\), Theorem~2.1 of that paper
bounds both heights. When \(n=2\), the restriction \(m\ge3\)
is exactly the degree hypothesis of Theorem~2.2 there.
The bounded heights give finite boxes for reduced numerators and
denominators. Filter by the original \(S\) and the equation.
Exchanging \((x,n)\) with \((y,m)\) replaces \(K\) by \(-K\)
and proves the other assertion.
\end{proof}

For \(m=2\) and \(n\ge5\) this yields one effective list of the
affine \(S\)-integral points with \(x\ne0,\pm1\) of the entire
hyperelliptic family. The other affine points lie over
\(x=0,1,-1\), where the radicands are \(K,K+1,K+(-1)^n\).
Their square roots are tested separately for membership in
\(\mathbb Z_S\). The points at infinity are described in the
proof of Theorem~\ref{iv:D}, using just the two local charts,
without \eqref{iv:abchyp}.

\subsection{Two varying exponents}
We strengthen the integral gap statement to arbitrary rational gaps.
Our only hypothesis beyond established results in this subsection
is the perfect-power gap estimate \(\mathrm P\).

\begin{theorem}\label{thm:ppgap}
Assume \(\mathrm P\). Fix \(K\in\mathbb Q^\times\) and \(B\ge1\)
an integer. There is an effective finite list of all
\[
 \begin{gathered}
 (x,y,m,n),\qquad y^m=x^n+K,\quad
 x,y\in\mathbb Q\setminus\{0,\pm1\},\\
 m,n\ge2,\qquad \min(\operatorname{den}(x),\operatorname{den}(y))\le B .
 \end{gathered}
\]
\end{theorem}
\begin{proof}
It suffices to treat \(\operatorname{den}(x)\le B\), then to
exchange the powers and reverse the sign of \(K\).
Write \(x=a/b,\ y=u/v,\ K=c/d\) in lowest terms with positive
denominators. In particular \(v^m\mid db^n\).
All primes of \(v\) divide \(d\) or are at most \(B\).
This is a fixed finite set \(S\) containing the prime factors of
both denominators.

\paragraph{Removing the short exponents.}
Set \(D=\max(\{2\}\cup\{v_q(d):q\mid d\})\).
If \(m\) or \(n\) is at most \(D\), apply Proposition~\ref{iv:beg}
for each such exponent. For \(m=n=2\) and each \(b\le B\),
the relation \(v^2\mid db^2\) implies \(v\mid db\).
Then
\[
 [db(y-x)] [db(y+x)] = d b^2 c
\]
is a factorization of a fixed nonzero integer into two signed
integers. Enumerating its divisors gives \(x,y\) by a linear system.

\paragraph{Exact denominators for large exponents.}
Suppose \(m,n>D\). If a prime \(q\mid d\) does not divide \(b\),
then \(v_q(y^m)=-v_q(d)\) because \(x\) is integral at \(q\).
This contradicts \(0<v_q(d)<m\). At every \(q\mid b\),
\[
     v_q(x^n)=-n v_q(b)<-D\le v_q(K).
\]
The ultrametric inequality with unequal valuations gives
\(m v_q(v)=n v_q(b)\). There are no other denominator primes, so
\begin{equation}\label{iv:exactden}
             v^m=b^n,\qquad u^m=a^n+K b^n,\qquad d\mid b^n.
\end{equation}
In particular \(\Delta=|K|b^n\) is a positive integer.

When the two signed powers have the same sign and both absolute
bases are at least two, apply \(\mathrm P\) to their magnitudes.
For opposite signs the maximum is at most \(\Delta\). If one
absolute base equals one, the maximum is at most \(1+\Delta\).
In all cases, writing \(\tau=4463/100\),
\[
 \max(|a|^n,|u|^m)\le 2^{160}\Delta^\tau,\qquad
 |a|\le 2^{80}\max(1,|K|)^{\tau/2}B^\tau .
\]
Thus there are finitely many pairs \(a,b\). If \(b=1\),
then \(v=1\) and the first inequality bounds both exponents
because both absolute bases are at least two.

\paragraph{Bounding the second exponent for \(b>1\).}
Fix one of the remaining pairs \(a,b\).
For related pure-power questions on recurrences see
\cite{Petho,SS}. Put \(g=\gcd(m,n)\).
The equality of denominators gives
\[
 \frac m g\ \bigm|\ v_q(b)\quad(q\mid b),\qquad
 \frac m g\le\log_2 b,\qquad m\le n\log_2 b,
\]
since \(m/g\) and \(n/g\) are coprime.
If \(|a|>b\), set \(J=|a|^{n/g}\).
When the signs agree, comparing \(J^g\) with the nearest
distinct \(g\)-th power gives
\[
 \Delta\ge J^g-(J-1)^g\ge J^{g-1}=|a|^{n(1-1/g)} .
\]
The second inequality follows by factoring the difference and
retaining its first term. Opposite signs give \(\Delta\ge J^g\).
Choose \(g_0\) with \(|a|^{g_0-1}>b^{g_0}\).
If \(g\ge g_0\), then
\[
          (|a|^{1-1/g_0}/b)^n\le |K|,
\]
which bounds \(n\), hence \(m\), or excludes the pair.
If \(g<g_0\), use \(m\le g\log_2 b\).

Now let \(|a|<b\). The finitely many \(n\) with
\(|x|^n\ge |K|/2\) are handled by \(m\le n\log_2 b\).
Otherwise \(y^m\) has the sign of \(K\) and
\[
     0<\left||y|^m/|K|-1\right|=|x|^n/|K|<1/2 .
\]
Let \(h(y)=\log\max(|u|,v)\ge\log 2\).
If \(|K|\ne1\), the real logarithm
\(\Lambda=m\log|y|-\log|K|\) is nonzero. Matveev
\cite[Corollary 2.3]{Mat} in degree one gives
\[
 -\log|\Lambda|\le C_K(1+\log m)h(y).
\]
Indeed take \(A_1=h(y), A_2=\log\max(|c|,d)\)
and \(B^*=m\) in that corollary. Each height parameter dominates
both the absolute value of the corresponding real logarithm
and \(0.16\). The bound applies even if the logarithms are dependent.
The mean value theorem gives
\(|\Lambda|\le2|x|^n/|K|\). For \(|K|=1\) use instead
\[
 |x|^n=\left||y|^m-1\right|\ge \big||y|-1\big|\ge1/v ,
\]
since \(y\ne\pm1\). In both cases an effective \(C'_K\) gives
\[
 n\log(b/|a|)\le C'_K(1+\log m)h(y).
\]
In the first case we absorbed \(\log(2/|K|)\) using \(h(y)\ge\log2\).
By \eqref{iv:exactden},
\(m h(y)\le n\log b+\log(1+|K|)\). Dividing by \(n\) yields
\[
 \frac{m}{1+\log m}
 \le \frac{C'_K(\log b+\log(1+|K|))}{\log(b/|a|)}.
\]
The left hand side increases to infinity for \(m>1\), so
\(m\) is bounded. The case \(|a|=b\) is absent by hypothesis.

\paragraph{Recovering the first exponent.}
Proposition~\ref{iv:beg} now finishes the proof.
There is also a direct way to recover \(n\) for the fixed \(a,b,m\).
Choose \(\theta^m=a\) and a primitive \(m\)-th root of unity
\(\zeta\). In \(\mathbb Q(\theta,\zeta)\) the factors
\(F_j=u-\zeta^j\theta^n\), \(0\le j<m\), have product \(K b^n\).
Enlarge the set of places to include infinity and the primes over
\(mabcd\). Each \(F_j\) is an algebraic integer and their product
is a unit away from this set, so each factor is such a unit.
The same holds for \(F_0-F_1=(\zeta-1)\theta^n\), since
\(\theta^m=a\) and \(\prod_{j=1}^{m-1}(1-\zeta^j)=m\).
By the effective two-variable unit equation theorem
\cite[Chapters 4--5]{EG}, there are finitely many computable possibilities
for \(w=F_0/(F_0-F_1)\) because \(1-w=-F_1/(F_0-F_1)\) is a unit too.
Thus
\[
 1+(\zeta-1)w=u/\theta^n,\qquad
 \frac{(1+(\zeta-1)w)^m-1}{K}=(b/a)^n .
\]
Test the left hand side of the second equality for membership in
\(\mathbb Q^\times\). At any prime of \(b\) its valuation must equal
\(n\) times the positive valuation of \(b\), determining at most one
\(n\). Direct substitution verifies the candidate and its signs.
\end{proof}

This proves both assertions of Theorem~\ref{iv:C}. Zero and unit
coordinates can recur indefinitely as the indices vary. A bound on
the support of both denominators suffices for the fixed-exponent
argument. In the two-varying-exponent proof the estimate for
\(|a|\) still involves \(b\), so a bound on prime support alone
would leave that step incomplete.

\section{Moving exponents and coefficients over number fields}\label{iv:fields}
The reduction of generalized Fermat equations to \(abc\) goes back
to Darmon and Granville \cite[Section 5.2]{DG}. The recent, withdrawn
note \cite{Alder} records the fixed-support application and the
difficulty of recovering individual coordinates over number fields.
We cite it for precedence only. For the wider orbifold finiteness
argument see van Schaick \cite[Theorem 1]{vanS}. Our aim here is to
recover the actual coefficient orbits, including the obstruction in
the class group, and to account for primes at which a coefficient
can be absorbed into a power.

\subsection{Height normalization and local residues}
Set \(d=[K:\mathbb Q]\). At a finite place \(v\), write \(v(z)\)
for the additive order normalized by a uniformizer, \(Nv\) for the
residue cardinality and \(\ell_v=d^{-1}\log Nv\). Write
\(\delta_K=d^{-1}\log|\operatorname{disc}K|\). For \(z\in K^\times\)
and \(t\in K\setminus\{0,1\}\), respectively, put
\[
 \begin{aligned}
 h(z)&=\sum_{v\ {\rm finite}}\max(0,-v(z))\ell_v+
 \frac1d\sum_{\sigma:K\hookrightarrow\mathbb C}\log\max(1,|\sigma z|),\\
 R_K(t)&=\sum_{\substack{v\ {\rm finite}\\ v(t)\ne0\ {\rm or}\ v(1-t)\ne0}}\ell_v.
 \end{aligned}
\]
Each complex embedding occurs once, with its conjugate also counted.

\begin{hypothesis}[Fixed degree]\label{iv:fieldabc}
For \(j=10,22\), set \(\lambda_j=(j+2)/(j+1)\). We use
\begin{equation}\label{iv:fixeddegree}
 h(t)\le\lambda_j\bigl(R_K(t)+\delta_K\bigr)+C_{d,j},\qquad
 C_{d,j}=2^{\,2^{((d+3)!)^{160}(j+2)^2}} .
\end{equation}
\end{hypothesis}
This is the specialization of the second conjunct of
\(\texttt{AbcInequalityFields.Statement}\) in \cite{FieldABC}.
The verification report \cite{FieldCheck} concerns the formal
statement. We display the exact input to separate this external
dependency from the arguments here. Any computable additive constants
for these two slopes would suffice.

For \(a,b\in K^\times\), \(n,m\ge2\), put \(l=\operatorname{lcm}(n,m)\).
At \(v\) write \(i_v=v(a)\), \(j_v=v(b)\).
Form the following table of allowed positive contact orders \(k\).
In each row retain the least positive solution \(c\) if it exists,
and delete an impossible row.
\[
\begin{array}{cclc}
 \text{position}&(v(t),v(1-t))&\text{conditions}&\text{period }e\\
 \hline
 0&(k,0)& k\equiv i_v\bmod n,\quad j_v\equiv0\bmod m & n\\
 1&(0,k)& i_v\equiv0\bmod n,\quad k\equiv j_v\bmod m &m\\
 \infty&(-k,-k)&-k\equiv i_v\bmod n,\quad -k\equiv j_v\bmod m &l
\end{array}
\]
Define \(\gamma_v\) as the maximum of zero and \(1-c/e\) over
the retained rows, and \(D(a,b;n,m)=\sum_v\gamma_v\ell_v\) over
finite places. This is a finite sum. When both coefficient orders
are zero modulo the relevant exponents all three minima equal their
periods. If all rows are deleted, the additional possibility
\((0,0)\) would require both congruences to be zero, so there is
no solution with \(xy\ne0\). The table gives necessary valuation
conditions. Unit residues can impose further restrictions.

\begin{proposition}\label{iv:charges}
Assume \eqref{iv:fixeddegree} for \(j=10\).
For \(a x^n+b y^m=1\), \(xy\ne0\), \(\rho(n,m)<1\), one has
\begin{equation}\label{iv:cost}
 h(a x^n)\le
 12\left(\delta_K+D(a,b;n,m)+\frac{\log2}{m}\right)+11 C_{d,10}.
\end{equation}
The cost \(D\) is invariant under changing \(a,b\) by arbitrary
\(n\)-th and \(m\)-th powers, respectively. If \(a,b\in U_S\),
it is at most \(\sum_{v\in S}\ell_v\).
\end{proposition}
\begin{proof}
The valuation patterns follow from \(t+(1-t)=1\) and the
ultrametric inequality. Each prime of the radical contributes
\(\ell_v\le(k/e+\gamma_v)\ell_v\). Summing the positive orders
of \(t\) and of \(1-t\) separately gives at most \(h(t)\) and
\(h(1-t)\), respectively, by the product formula. The negative
orders have the same magnitude and are counted only once, against
\(h(t)\). Since \(h(1-t)\le h(t)+\log2\) by the triangle
inequality at the embeddings, this gives
\[
 R_K(t)\le \rho(n,m)h(t)+D(a,b;n,m)+(\log2)/m.
\]
As in Proposition~\ref{iv:abcprop}, \(\rho(n,m)<1\) implies
\(\rho(n,m)\le5/6\). Thus \(1-\lambda_{10}\rho(n,m)\ge1/11\).
Substitution proves \eqref{iv:cost}. The two statements on \(D\)
follow directly from the congruences and \(0\le\gamma_v\le1\).
\end{proof}

If \(d\) and \(\delta_K+D\) are bounded in a varying family,
one finite list of algebraic parameters works across the family.
Indeed, for degree \(e\le d\) and height at most \(H\), each
coefficient of the primitive integral minimal polynomial is bounded
by \(2^e\exp(eH)\). To see this, multiply the usual elementary
symmetric function bounds by the absolute leading coefficient.
Its product with the \(\max(1,|\cdot|)\) of all conjugates is
\(\exp(eh)\), by Gauss's lemma at the finite places.
An integer strict upper bound obtained by outward approximation
suffices. Enumerate the polynomials, then test their roots in the
given field. The size of this algorithm precludes general practical
enumeration.

\subsection{Reconstruction and the exceptional coordinates}

\begin{proof}[Proof of Theorem~\ref{iv:E}]
Replace \(D\) in \eqref{iv:cost} by \(\sum_{v\in S}\ell_v\)
and \(m\) by two on its right side. Call the resulting bound \(H\).
Enumerate \(t\in K\setminus\{0,1\}\) as above. Use the following
procedure independently for \((z,r)=(t,n),(1-t,m)\).
If \(z\in U_S\), every \(r\ge2\) works with representative
\(x_z=1,\ a_z=z\). Otherwise let
\[
 G_z=\gcd_{v\notin S,\ v(z)\ne0}|v(z)|.
\]
Here and below orders involve only finite places. For each divisor
\(r\ge2\) of \(G_z\), test the fractional ideal
\[
 I_{z,r}=\prod_{v\notin S}\mathfrak p_v^{\,v(z)/r}
 \quad\text{in }\mathcal O_{K,S}
\]
for principality. Indeed \(a_z x_z^r=z\) with \(a_z\in U_S\)
forces \((x_z)=I_{z,r}\). Conversely a generator \(x_z\) supplies
\(a_z=z/x_z^r\in U_S\). All generators differ by \(S\)-units.
One can compute the class group of \(\mathcal O_K\), quotient
by the classes of primes in \(S\), solve for a product of these
primes making the ideal principal over \(\mathcal O_K\), and
compute its generator by the algorithms of \cite{Cohen}.
This also handles negative orders. Pair the lists and retain just
the hyperbolic signatures. This proves both directions of the
orbit assertion.

For fixed coefficients take \(S\) containing their supports.
There is a computable lower bound \(\eta_d>0\) for the heights of
nonzero algebraic numbers of degree at most \(d\) that are not
roots of unity. In the polynomial enumeration with \(H=1\),
test roots of unity by orders up to \(2d^2\). Indeed
\(\varphi(q)^2/q\ge1/2\) by multiplying the prime-power factors.
Any nonzero element of height zero is torsion, since its positive
powers stay in the finite list. For all other nonzero roots
approximate their heights until positive rational lower bounds
are obtained, and take their minimum together with one. Thus
\[
 n h(x)\le H+h(a),\qquad
 m h(y)\le H+\log2+h(b).
\]
For a nontorsion coordinate divide by \(\eta_d\) and factor the
finitely many binomials over \(K\). For a torsion coordinate
enumerate \(\mu(K)\) and use the exponent classes modulo its
order. When \(xy=0\), the remaining coordinate satisfies
\(a x^n=1\) or \(b y^m=1\), and the same argument applies with
zero parameter height. The exponent of the zero coordinate is
free, subject to the signature.

For \(Y^2=\alpha+\beta X^n\) use \(a=-\beta/\alpha\),
\(b=1/\alpha\), \(m=2\). At \(Y=0\) the bound
\(n h(X)\le h(a)\) suffices. Thus any integer strictly above
\((H+h(a))/\eta_d\) is a valid threshold. For larger indices the
finite fibres depend only on the exponent modulo \(|\mu(K)|\)
and the tests at zero. The calculation at infinity in the proof of
Theorem~\ref{iv:D} works over \(K\), giving one point for odd \(n\)
and the square roots of \(\beta\) for even \(n\).
\end{proof}

\begin{example}\label{iv:class}
In \(K=\mathbb Q(\sqrt{-5})\) with \(S=\varnothing\), the
parameter \(t=2\) has \(G_t=2\) but \(I_{t,2}\) is not principal.
Indeed \((2)=(2,1+\sqrt{-5})^2\) and the norm equation
\(u^2+5v^2=2\) has no integer solution. Thus the pair
\((2,5)\) fails the first test even though \(1-t=-1\) is a unit.
Conversely, \(t=2\) over \(\mathbb Q\) with \(S=\{2\}\) permits
every hyperbolic pair. Taking \(x=2^j,\ a=2^{1-jn}\), \(y=1,\ b=-1\)
shows why there is no uniform bound for unnormalized coordinates.
\end{example}

\subsection{The four low signatures and the fixed-gap problem}
The denominator ideal of \(z\in K^\times\) is
\(\mathfrak d(z)=\prod_v\mathfrak p_v^{\max(0,-v(z))}\), and
\(\mathfrak d(0)=\mathcal O_K\). 

\begin{proposition}\label{iv:low}
Fix \(a,b\in K^\times\). Require \(x\) or \(y\) to be in
\(\mathcal O_{K,S}\). For \(\rho(n,m)\ge1\) all solutions of
\(a x^n+b y^m=1\) can be computed without Hypothesis~\ref{iv:fieldabc}.
For \((n,m)\ne(2,2)\) they form a finite set. For \((2,2)\)
there is a finite description by cosets of subgroups of a group of
norm-one units. The same conclusions hold if instead
\(\min(N\mathfrak d(x),N\mathfrak d(y))\le B\) for a fixed \(B\ge1\).
\end{proposition}
\begin{proof}
Up to interchange the pairs are
\((2,2),(2,3),(2,4),(3,3)\), by the calculation after
Corollary~\ref{cor:allpairs}. Add to \(S\) all primes dividing
two or supporting \(a,b\), obtaining \(S'\). Outside \(S'\)
one integral coordinate forces the other to be integral. For
the last three pairs use \cite[Theorem 2.1]{BEG} on
\(1-a X^n=b y^m\), adding archimedean places in its notation.
The polynomial is separable of degree at least two, and \(m\ge3\).
The resulting height bounds give finite lists by polynomial
enumeration. Filter by the original condition.

For the conic let \(M=K[z]/(z^2+b/a)\), a quadratic field or a
split algebra, and denote the image of \(z\) by \(\xi\). Since
the basis \(1,\xi\) has unit discriminant outside \(S'\), the
integral closure of \(\mathcal O_{K,S'}\) there has this basis.
With the involution \(\xi\mapsto-\xi\), we have
\[
 N_{M/K}(x+\xi y)=1/a,\qquad
 x=(u+\bar u)/2,\quad y=(u-\bar u)/(2\xi),\quad u=x+\xi y .
\]
Hence \(u\) is an \(S'\)-unit in \(M\). Solving the norm equation
on unit groups is integral linear algebra with the torsion
relations included, using \cite{Cohen}. To impose the original
integrality condition, at each \(v\in S'\setminus S\) the permitted
coordinate has nonnegative valuation. The equation bounds the
other valuation below, for instance
\(2v(y)\ge\min(0,v(a))-v(b)\) when \(v(x)\ge0\).
Thus at every prime of \(M\) above \(v\), \(u\) has order bounded
below. The fixed norm bounds those orders above as well. Enumerate
these orders and impose them by linear equations on the units.
Within each coset the varying multiplier is a unit at all these
primes. The remaining test on \(x\) or \(y\) reduces to a finite congruence, since
in the two inverse formulas all denominators and the orders of
the initial \(u,\bar u\) are fixed. Reduction of the multiplier
modulo sufficiently high prime powers therefore determines
integrality, and the kernel of reduction has finite index.
Taking the union over the two choices proves the assertion.

For the bounded norm version, enumerate integral ideals of norm
at most \(B\) and treat each as an upper bound for the denominator
by divisibility. Use their supports in enlarging \(S'\), starting
with \(S=\varnothing\). At a tested prime replace \(v(x)\ge0\)
by \(v(x)\ge-h_v\) where \(h_v\) is its order in the chosen ideal.
The lower bound above now uses \(\min(0,v(a)-2h_v)\), and the
same finite congruence argument applies.
\end{proof}

Taking \(a=-1/c,\ b=1/c\) with \(c\in K^\times\) solves the
fixed-gap problem \(y^m-x^n=c\) under these denominator conditions
by combining Theorem~\ref{iv:E} and Proposition~\ref{iv:low}.
The conic exception is substantial. In \(\mathbb Q(\sqrt2)\)
take \(u=(1+\sqrt2)^{2j}\), \(x=(u-u^{-1})/2\),
\(y=(u+u^{-1})/2\). The two powers are conjugate, so both
coordinates are integral and \(y^2-x^2=1\) for every \(j\ge1\).

\subsection{A cubic factorization with moving auxiliary functions}
For the final application let \(P=X+1,\ Q=X^2-X+1\). It is enough
to control the auxiliary function near the zeros of \(PQ\).
\begin{corollary}\label{iv:fieldcube}
Assume \eqref{iv:fixeddegree} for \(j=22\). Fix \(K,S\), including
all primes above three in \(S\). Let \(R\in K(X)^\times\) have
neither zero nor pole on \(PQ=0\), and require
\[
 v(R(x))=0\quad\text{if } v\notin S,\quad v(x^3+1)>0
\]
for \(x\in K\) away from its zeros and poles. Let \(c\in U_S\),
\(m\ge2,\ \alpha,\beta\in\mathbb Z\), and
\[
 \min\!\left(\frac m{\gcd(m,\alpha)},\frac m{\gcd(m,\beta)}\right)\ge4.
\]
On the normalization of \(Y^m=c P^\alpha Q^\beta R\), all \(K\)-points
away from zeros and poles of \(P,Q,R\) and \(0,\infty\) project
into one computable finite set depending only on \(K,S\).
All \(K\)-points are computable for each member.
\end{corollary}
\begin{proof}
Take \(t=-x^3\). Nonzero orders of \(t\) have magnitude at least
three. At \(v\notin S\) with \(v(1-t)>0\), \(x\) is a unit and
exactly one of \(P,Q\) has positive order since \(Q(-1)=3\).
If this factor is \(P\), the equation gives \(m\mid\alpha v(P(x))\);
the other case gives \(m\mid\beta v(Q(x))\). Hence \(v(1-t)\ge4\).
Counting positive and negative orders as above yields
\[
 R_K(t)\le\sum_{v\in S}\ell_v+\frac{11}{12}h(t)+\frac{\log2}{4}.
\]
Now \(1-\lambda_{22}(11/12)=1/23\). Enumerate the bounded \(t\),
extract the cube roots of \(-t\) in \(K\) and test the \(m\)-th
powers. For all omitted fibres factor the numerator and denominator
and use Lemma~\ref{lem:unit}, whose proof over a characteristic-zero
residue field works verbatim with \(K\) in place of \(\mathbb Q\).
For a given \(R\) the local hypothesis can always be ensured by
enlarging \(S\) to include coefficients' denominator primes and
the prime divisors of numerator and denominator resultants with
\(PQ\), after clearing denominators. At any remaining prime both
polynomials evaluate to units whenever \(PQ\) vanishes on reduction.
\end{proof}
For example \(R=1+(X^3+1)F(X)\) with \(F\in\mathcal O_{K,S}[X]\)
needs no further primes, regardless of its degree. Its own zero
fibres are treated separately and can vary with \(F\).

\section{Limitations and open problems}
Theorem~\ref{thm:dense} concerns the full linear system on a fixed
elliptic quotient. Density there gives neither density in the moduli
space of all curves nor an asymptotic proportion in a height ordering.
For \(s=1\) the construction uses the absence of other rational points
on the quotient. For larger \(s\), the bound on the degree of the
prescribed fibre ensures surjectivity of restriction.
The geometric variation and the index computations are independent of
the recent hypotheses. For even \(r\) in Theorem~\ref{thm:fareyhyper}
our two divisor degrees are both even. Determining the index there, or
exhibiting a Brauer--Manin explanation for these cyclic failures, requires further
arguments. For the diagonal criterion, retaining one position per bad
prime is essential. When a residual order is small, the resulting equation
with coefficients may still be difficult. In the two-cubes construction,
a zero or pole of the auxiliary factor at a relevant residue can change
the divisibility test. In the varying-exponent problem, the bound on one
denominator is used in the proof based on \(\mathrm P\).
Corollary~\ref{cor:allpairs} uses a different input.

\section{Code and reproducibility}
No proof relies on a numerical approximation. The script
\texttt{verify\_iv.py}, contained in the baseline archive
\texttt{Descenso\_I\_IV\_Zenodo.zip} of the computational companion
\cite{CodeV5}, \href{https://doi.org/10.5281/zenodo.25401193}{doi:10.5281/zenodo.25401193}, uses Python 3 integer arithmetic and reduced fractions
to check the identities, factorizations, translated ratios, exceptional
valuations, finite-field counts and local witnesses. Run
\texttt{python3 verify\_iv.py} with assertions enabled. No random choices,
floating point computations or accelerator are involved. The script checks
the finite arithmetic printed here. It does not repeat the computations in
the cited Diophantine classifications.

\section{Provenance statement}
OpenAI ChatGPT and Codex assisted in organizing the arguments, searching
the literature, drafting proofs, producing the verification script and
checking the typeset manuscript. The exact finite checks were executed
on a CPU. Anthropic Claude added the citation of the archived code and the explanatory comments in its programs. No formal verification or independent human certification of
the proofs is claimed.

\end{document}